\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,enumitem}
\ifdefined\pdfglyphtounicode
  \begingroup
  \def\MapGlyph#1/#2\relax{\pdfglyphtounicode{#1}{#2}}
  \makeatletter
  \@for\GlyphPair:=%
    parenleftbig/0028,parenleftBig/0028,parenleftbigg/0028,parenleftBigg/0028,%
    parenrightbig/0029,parenrightBig/0029,parenrightbigg/0029,parenrightBigg/0029,%
    braceleftbig/007B,braceleftBig/007B,braceleftbigg/007B,braceleftBigg/007B,%
    bracerightbig/007D,bracerightBig/007D,bracerightbigg/007D,bracerightBigg/007D,%
    bracketleftbig/005B,bracketleftBig/005B,bracketleftbigg/005B,bracketleftBigg/005B,%
    bracketrightbig/005D,bracketrightBig/005D,bracketrightbigg/005D,bracketrightBigg/005D,%
    floorleftbig/230A,floorleftBig/230A,floorleftbigg/230A,floorleftBigg/230A,%
    floorrightbig/230B,floorrightBig/230B,floorrightbigg/230B,floorrightBigg/230B,%
    summationtext/2211,summationdisplay/2211,producttext/220F,productdisplay/220F,%
    integraltext/222B,integraldisplay/222B,uniontext/22C3,uniondisplay/22C3,%
    intersectiontext/22C2,intersectiondisplay/22C2,logicalortext/22C1,logicalordisplay/22C1,%
    circleplustext/2A01,circleplusdisplay/2A01,radicalbig/221A,vextendsingle/007C,%
    vextenddouble/2016,hatwide/005E,parenlefttp/239B,parenrighttp/239E,%
    parenleftbt/239D,parenrightbt/23A0,bracelefttp/23A7,bracerighttp/23AB,%
    braceleftmid/23A8,bracerightmid/23AC,braceleftbt/23A9,bracerightbt/23AD%
  \do{\expandafter\MapGlyph\GlyphPair\relax}
  \makeatother
  \endgroup
\fi
\usepackage[expansion=false]{microtype}
\usepackage[hcentering,width=153mm,height=238mm,headheight=14pt,headsep=16pt,footskip=24pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,60,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={F{\o}lner Sequences, Information and Variational Principles for Amenable Group Actions},pdfauthor={Ziqing Ding}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathcal C}
\newcommand{\Q}{\mathcal Q}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Pb}{\mathrm P_\infty}
\newcommand{\Ds}{\mathrm D}
\newcommand{\fn}{F{\o}lner}
\newcommand{\Av}{A}
\newcommand{\Info}{I_\mu}
\newcommand{\dd}{\,d}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{https://doi.org/#1}}}}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2em,itemsep=3pt,topsep=4pt}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{42\p@}{30\p@}{}{}
\patchcmd{\@maketitle}{34\p@}{16\p@}{}{}
\patchcmd{\@setauthors}{\footnotesize}{\normalsize}{}{}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\textsc{\authors}}{}{}
\makeatother

\title[Information and variational principles]{F{\o}lner Sequences, Information and Variational Principles for Amenable Group Actions}
\author{Ziqing Ding}
\date{}
\begin{document}
\lefthyphenmin=3\relax\righthyphenmin=3\relax
\begin{abstract}
In this paper, we compare the integrated upper local entropy of a measure with the packing topological entropy of a set of full measure. We prove that the supremum of their difference equals the exponential growth rate of the number of distinct sets of each cardinality in the \fn\ sequence. If the pointwise ergodic theorem holds for bounded functions, we obtain the same equality for ergodic measures when the group is abelian. Finally, on one locally finite group we realize any prescribed values $a$ and $b$ of the two suprema, respectively, where $0\le b\le a\le\infty$. For fixed $a$ all the sequences have the same intersection pattern.
\end{abstract}
\maketitle

\section{Introduction}

Kolmogorov introduced measure-theoretic entropy for measure-preserving transformations. Later, Adler, Konheim and McAndrew introduced topological entropy for continuous maps. The classical variational principle relates these two entropies by taking the supremum of the measure-theoretic entropies over all invariant Borel probability measures. In 1973, Bowen defined topological entropy for noncompact sets by a construction analogous to that of Hausdorff measure (see \cite[Section~1]{FHu}). For a subset of a dynamical system there may be no invariant probability measure giving full measure to the set. By considering all Borel probability measures, Feng and Huang \cite[Theorems~1.2 and~1.3]{FHu} established variational principles for Bowen entropy and packing entropy of nonempty compact sets. The lower local entropy occurs in the former and the upper local entropy in the latter.

For amenable group actions, Dou, Zheng and Zhou \cite[Theorem~1.3 of the preprint]{DZZ} obtained the variational principle for packing topological entropy of nonempty Borel sets. Ding, Chen and Zhou \cite[Theorem~1.1]{DCZ} proved the corresponding result for packing topological pressure under the assumption that the pressure is greater than the uniform norm of the potential. Both results were obtained for sequences $\{F_n\}_{n=1}^{\infty}$ of finite subsets of the group satisfying
\[
                 \lim_{n\to\infty}\frac{|F_n|}{\log n}=\infty .
\]
Observe that by repeating each $F_n$ a sufficiently large finite number of times one can make this condition fail. Such repetitions change neither the packing topological entropy nor the upper local entropy. It is therefore natural to ask how the number of \emph{distinct} sets $F_n$ of a given cardinality affects the variational principle.

Let $G$ be a countably infinite discrete amenable group and let $\{F_n\}_{n=1}^{\infty}$ be a left \fn\ sequence in $G$. For a compact metric $G$-system $(X,G)$ with metric $d$, denote by $M(X)$, $M(X,G)$ and $E(X,G)$ the sets of Borel probability measures, invariant Borel probability measures and ergodic invariant Borel probability measures on $X$, respectively. For a nonempty finite subset $F$ of $G$, let
\[
 d_F(x,y)=\max_{g\in F}d(gx,gy),\qquad
 B_F(x,\epsilon)=\{y\in X:d_F(x,y)<\epsilon\}.
\]
For $\mu\in M(X)$ the upper local entropy at $x$ and its integral are given by
\[
 \overline h_\mu(x,\{F_n\})=\lim_{\epsilon\downarrow0}\limsup_{n\to\infty}
       \frac{-\log\mu(B_{F_n}(x,\epsilon))}{|F_n|},\qquad
 \overline h_\mu(\{F_n\})=\int_X\overline h_\mu(x,\{F_n\})\,d\mu(x).
\]
The lower local entropy $\underline h_\mu$ is defined similarly by taking the lower limit. Let $h^{P}_{\rm top}(Z,\{F_n\})$ be the packing topological entropy of $Z$ (see Section~\ref{sevgap}). We shall omit $\{F_n\}$ when the sequence is fixed.
In order to compare these quantities we put
\[
 \Delta_{\rm all}=\sup\{\overline h_\mu(\{F_n\})-h^{P}_{\rm top}(Z,\{F_n\}):
                  \mu\in M(X),\ \mu(Z)=1\},
\]
where the supremum is taken over all compact metric $G$-systems and Borel sets $Z$ of finite packing topological entropy as well as over the indicated measures. Replacing $M(X)$ by $E(X,G)$, we denote the corresponding supremum by $\Delta_{\rm erg}$. Put
\[
 \kappa=\limsup_{m\to\infty}\frac{1}{m}
       \log\big(1+\#\{F_n:|F_n|=m\}\big).
\]
Throughout this paper each distinct set is counted only once and all logarithms are natural.

By the pointwise ergodic theorem of Lindenstrauss \cite{Li99,Li}, the ergodic averages of bounded functions converge almost everywhere along tempered \fn\ sequences. We shall use the following property of $\{F_n\}$. For every ergodic probability preserving action of $G$ on $(X,\mu)$ and every $f\in L^\infty(\mu)$,
\[
 \tag{$\mathrm P_\infty$}
     \frac1{|F_n|}\sum_{g\in F_n}f(gx)\longrightarrow\int_X f\,d\mu
                  \quad\text{for }\mu\text{-almost every }x .
\]
Adding a single element to each $F_n$ does not affect this property. On the other hand, if $\alpha$ is a finite measurable partition, the measure of the element containing $x$ in $\bigvee_{g\in F_n}g^{-1}\alpha$ may decrease considerably on adjoining one more partition. The decrease depends on the conditional probability of the extra symbol given the symbols already observed. This leads us to compare $\Delta_{\rm erg}$ with the corresponding difference for the Shannon--McMillan--Breiman formula.
For a $G$-invariant sub-$\sigma$-algebra $\C$ let $\mu_x$ be a conditional measure given $\C$. Write $\alpha^F=\bigvee_{g\in F}g^{-1}\alpha$ and denote the entropy of $\alpha$ relative to $\C$ by $h_\mu(G,\alpha\mid\C)$. Put
\[
 \Delta_{\rm rel}=\sup\int_X\left(\limsup_{n\to\infty}
     \frac{-\log\mu_x(\alpha^{F_n}(x))}{|F_n|}
              -h_\mu(G,\alpha\mid\C)\right)d\mu(x),
\]
where we take all ergodic probability preserving actions, finite measurable partitions $\alpha$ and invariant sub-$\sigma$-algebras $\C$. For the trivial $\C$ we have the ordinary information of $\alpha^{F_n}$. Now we state our main result.

\begin{thm}\label{main}
Let $G$ be a countably infinite discrete amenable group.
\begin{enumerate}
\item For every left \fn\ sequence in $G$, $\Delta_{\rm all}=\kappa$. If the sequence satisfies $(\Pb)$, then
\[
 0\le\Delta_{\rm erg}\le\Delta_{\rm rel}=\Delta_{\rm all}=\kappa .
\]
Moreover, the supremum defining $\Delta_{\rm rel}$ with $\C$ restricted to the trivial $\sigma$-algebra is equal to $\Delta_{\rm erg}$.
\item If $G$ is abelian and $\{F_n\}$ satisfies $(\Pb)$, then $\Delta_{\rm erg}=\kappa$. In taking the supremum for ordinary information it suffices to consider finite partitions of one fixed ergodic rotation of entropy zero. Under $(\Pb)$ the equality $\Delta_{\rm erg}=\kappa$ also holds if $G$ has a subgroup of finite index with finite commutator subgroup (Corollary~\ref{finiteindex}).
\item Let $G=\mathrm{SL}_2(\overline{\mathbb F}_2)$. There exist left \fn\ sequences $\{F_n^{a,b}\}$ satisfying $(\Pb)$, one for each $0\le b\le a\le\infty$, such that
\[
       \Delta_{\rm all}=a,\qquad \Delta_{\rm erg}=b.
\]
For fixed $a$ and any $0\le b,b'\le a$ there is a bijection $\pi:G\to G$ with
$\pi(F_n^{a,b})=F_n^{a,b'}$ for every $n$. Furthermore, we can choose an ergodic measure $\mu$ of entropy zero on the binary full shift and a Borel set $Z$ of full measure such that, for all these sequences,
\[
 h^{P}_{\rm top}(Z,\{F_n^{a,b}\})=0,\qquad
 \overline h_\mu(x,\{F_n^{a,b}\})=
 \limsup_{n\to\infty}
 \frac{-\log\mu([x]_{F_n^{a,b}})}{|F_n^{a,b}|}=b
\]
on a common set of full measure, independently of $a$ and $b$. Here $[x]_F$ denotes the cylinder determined by $x$ on $F$.
\end{enumerate}
\end{thm}

We remark here that the equality $\Delta_{\rm all}=\kappa$ concerns all probability measures. In fact the difference $\kappa$ can be attained on a compact set of packing entropy zero, and also on one of positive packing entropy. In particular, when $\kappa>0$, taking the zero potential in the latter example gives strict inequality in the first comparison of \cite[Theorem~1.1]{DCZ} if the growth assumption is omitted. Wang and Zhang \cite{WZ} considered the variational principles for arbitrary subsets of a system generated by one map. In our examples the sets can be taken compact and the discrepancy arises from the choice of the \fn\ sequence.

For an ergodic measure the lower local entropy equals the measure-theoretic entropy $h_\mu(X,G)$ under $(\Pb)$. We shall show that $\Delta_{\rm erg}=0$ is then equivalent both to the ordinary Shannon--McMillan--Breiman theorem for all ergodic actions and finite partitions and to the Brin--Katok formula with both limits for all compact metric systems and ergodic measures. Thus, taking $b=0<a$ in (3), we obtain sequences for which both ordinary formulas hold, although the relative information formula fails. For $b=a$ the entire difference is attained by the coordinate partition of the same binary system. The bijection in (3) preserves all intersections of the sets but need not preserve the group operation.
We also consider a sequence of factor maps. In this case the same comparisons hold for the weighted local entropies and information defined below. For weighted Bowen pressure a further condition on the averages at the different levels is needed. In the case of one level we obtain the covering variational principle for all systems and continuous potentials if and only if $(\Pb)$ holds, irrespective of the value of $\kappa$.

\section{Preliminaries}\label{proofbase}

\subsection{Notation and entropy}
Let $\mathcal F(G)$ denote the collection of nonempty finite subsets of $G$. Recall that $\{F_n\}\subset\mathcal F(G)$ is a left \fn\ sequence if
\[
  \lim_{n\to\infty}\frac{|gF_n\triangle F_n|}{|F_n|}=0\qquad(g\in G).
\]
Since $G$ is infinite, $|F_n|\to\infty$. We do not require the sets to be increasing. Recall that the sequence is tempered if $|\bigcup_{l<n}F_l^{-1}F_n|\le C|F_n|$ for some $C$ and every $n$. For a function $f$ put $f_F(x)=\sum_{g\in F}f(gx)$ and $\Av_F f(x)=f_F(x)/|F|$. The closed Bowen ball is denoted by $\overline B_F(x,\epsilon)$. All actions are left actions, and the probability spaces are standard. We shall also use the condition
\[
 \tag{D}
 \log(1+|\F_R|)=o(R),\qquad
 \F_R=\{F_n:R\le |F_n|<2R\},\quad R=2^j\to\infty .
\]
It is equivalent to $\sum_F e^{-\delta |F|}<\infty$ for every $\delta>0$, the sum being over distinct members of the sequence. Indeed, the contribution of $\F_R$ lies between $|\F_R|e^{-2\delta R}$ and $|\F_R|e^{-\delta R}$.
Let $\alpha$ be a finite or countable measurable partition with $H_\mu(\alpha)<\infty$. For a $G$-invariant sub-$\sigma$-algebra $\C$ we write
\[
 \Info(\alpha^F\mid\C)(x)=-\log\mu_x(\alpha^F(x)),\qquad
 h(\alpha\mid\C)=h_\mu(G,\alpha\mid\C)=
       \inf_{F\in\mathcal F(G)}\frac{H_\mu(\alpha^F\mid\C)}{|F|}.
\]
Here $g^{-1}\C=\C$ modulo null sets for each $g$, but the individual elements of $\C$ need not be invariant. We write $I$ for $I_\mu$ when the measure is fixed and omit $\C$ when it is trivial. For a finite-valued function $Y$ we identify $Y$ with its level partition and write $Y_F(x)=(Y(gx))_{g\in F}$ for the $F$-name of $x$. Thus $I(Y_F\mid\C)$ denotes the information of the observed value. For coordinates on a full shift we use $(gx)_h=x_{hg}$.

Let $k\ge1$. For $1\le i\le k$ let $\{F_{i,n}\}_{n\ge1}$ be left \fn\ sequences satisfying
\[
 \varnothing=F_{0,n}\subseteq F_{1,n}\subseteq\cdots\subseteq F_{k,n},
 \qquad |F_{i,n}|/t_n\longrightarrow b_i,\qquad t_n\to\infty,
\]
where $t_n>0$ and $0=b_0<b_1\le\cdots\le b_k<\infty$. Write $c_i=b_i-b_{i-1}$ and $S_{i,n}=F_{i,n}\setminus F_{i-1,n}$. We say that this array satisfies $(\Pb)$ or $(\Ds)$ if each sequence $\{F_{i,n}\}_n$, $1\le i\le k$, does so. Given partitions $\alpha_1,\ldots,\alpha_k$ on the same space, put
\[
 \Q_n=\bigvee_{i=1}^k\alpha_i^{F_{i,n}},\qquad
 \beta_i=\bigvee_{j=i}^k\alpha_j,\qquad
 H_c=\sum_{i:c_i>0} c_i h(\beta_i\mid\C).
\]
A point of $S_{i,n}$ occurs precisely in $F_{i,n},\ldots,F_{k,n}$, so that $\Q_n=\bigvee_i\beta_i^{S_{i,n}}$. The weighted information formula means that $t_n^{-1}\Info(\Q_n\mid\C)\to H_c$ almost everywhere.
Let $\pi_i:(X_i,G)\to(X_{i+1},G)$, $1\le i<k$, be continuous surjections commuting with the actions. We call this sequence of factor maps a tower and denote the metric on $X_i$ by $d_i$. Denote by $\tau_i$ the composition from $X_1$ to $X_i$, with $\tau_1$ the identity. For $\mu\in M(X_1,G)$ put
\[
 B_n(x,r)=\bigcap_{i=1}^k \tau_i^{-1}B_{F_{i,n}}(\tau_i x,r),\qquad
 h_c(\mu\mid\C)=\sum_{i:c_i>0} c_i\sup_{\xi}h(\tau_i^{-1}\xi\mid\C),
\]
where $\xi$ ranges over the finite Borel partitions of $X_i$ and $\C$ is on $X_1$. The local entropies are defined as in the introduction with $B_n$ and $t_n$ in place of $B_{F_n}$ and $|F_n|$. For the relative formulas we use $\mu_x$ in place of $\mu$. We write $h_c(\mu)$ for $h_c(\mu\mid\C)$ when $\C$ is trivial. For $k=1$, $F_{1,n}=F_n$ and $t_n=|F_n|$ these definitions reduce to the preceding ones. The first two assertions of Theorem~\ref{main} will be proved in this more general setting.

\subsection{A choice of representatives}
We first prove a consequence of $(\Pb)$ which will be used to choose a subsequence of $\{F_n\}$.

\begin{lem}\label{net}
Suppose $(\Pb)$ holds. For every $\eta>0$ and $0<a<A<\infty$, any family chosen from $\{F_n:aR\le|F_n|\le AR\}$ with pairwise symmetric differences of size at least $\eta R$ has at most $\exp(o(R))$ members.
\end{lem}
\begin{proof}
Suppose to the contrary that for some $\gamma>0$ and arbitrarily large $R$ there exist $m=\lfloor e^{\gamma R}\rfloor$ such sets $F^1,\ldots,F^m$. Let $\{Z_g:g\in G\}$ be independent standard normal random variables. Put $X_i=R^{-1}\sum_{g\in F^i}Z_g$ and $U_i=\sqrt{\eta/(2R)}Y_i$, where the $Y_i$ are independent standard normal variables independent of the $Z_g$. For $i\ne j$ we have
\[
 \E(X_i-X_j)^2=R^{-2}|F^i\triangle F^j|\ge\eta/R=\E(U_i-U_j)^2 .
\]
It follows that $\E\max_i X_i\ge\E\max_i U_i$. In fact, let $\Phi(z)=\beta^{-1}\log\sum_i e^{\beta z_i}$, $\beta>0$, and $w_i=\partial_i\Phi(\sqrt t X+\sqrt{1-t}U)$. By Gaussian integration by parts,
\[
 \frac d{dt}\E\Phi(\sqrt t X+\sqrt{1-t}U)
 =\frac\beta4\sum_{i,j}\E(w_iw_j)
 \left[\E(X_i-X_j)^2-\E(U_i-U_j)^2\right]\ge0.
\]
Integrating over $[0,1]$ and letting $\beta\to\infty$, we obtain the desired inequality. Since $\Prob\{\max_i Y_i>\sqrt{\log m}\}\to1$ and $\E(\max_i Y_i)^-\le\E|Y_1|$, the lower limit of $\E\max_i X_i$ is positive.

On the other hand, replace $Z_g$ by $\max(-L,\min(L,Z_g))$. These variables have mean zero. For fixed $L$, $(\Pb)$ applied to the Bernoulli shift shows that the maximum of the absolute values of the corresponding sums divided by $R$ tends to zero almost surely. Indeed $|F^i|\le AR$ and the least index of any of these sets tends to infinity. By bounded convergence the same holds in mean. To estimate the remaining terms, put $T_g=(|Z_g|-L)_+$. For any $u>0$, by taking exponentials and bounding a maximum by a sum we have
\[
 \E\max_i R^{-1}\sum_{g\in F^i}T_g
 \le \frac{\log m}{uR}+\frac A u\log\E e^{uT_e}.
\]
Letting first $R$, then $L$ and finally $u$ tend to infinity, we obtain a contradiction.
\end{proof}

For $R=2^j$ consider the indices for which $R\le t_n<2R$. Fix $0<\eta<1$. At each level choose a maximal family with symmetric differences of cardinality at least $\eta R$ and associate to each $F_{i,n}$ a member within $\eta R$ of it. Divide $[R,2R)$ into at most $\lceil1/\eta\rceil$ intervals of length at most $\eta R$. Two indices are put in the same class if the associated sets agree at every level and the two normalizing constants belong to the same interval. By Lemma~\ref{net} there are $\exp(o(R))$ classes for fixed $\eta$. Choose one representative from each nonempty class. Taking $\eta=1/l$ on successive ranges of $j$, each starting so late that the number of classes is at most $e^{R/l}$, we obtain indices $r=r(n)$ such that
\begin{equation}\label{near}
 |t_n-t_r|+\sum_i|F_{i,n}\triangle F_{i,r}|=o(t_n),
 \qquad \sum_{r} e^{-\delta t_r}<\infty\quad(\delta>0).
\end{equation}
In the sum each representative occurs once. The representatives are taken in the original order. Under $(\Ds)$ we may use a representative for each distinct tuple $(F_{1,n},\ldots,F_{k,n})$ in a dyadic interval. In fact $|F_{i,n}|$ lies between $aR$ and $AR$ for fixed $0<a<A$ and all large $R$. Multiplying the bounds for the finitely many levels gives $\exp(o(R))$ tuples. For equal tuples $t_n/t_r\to1$, since $|F_{1,n}|/t_n\to b_1>0$.

\subsection{Information of a partition}\label{original}

\begin{lem}\label{basic}
Let $\{F_n\}$ be a \fn\ sequence such that $\sum_n e^{-\delta|F_n|}<\infty$ for every $\delta>0$. Let $(X,\mu,G)$ be ergodic and suppose $\Av_{F_n}f\to\int f\,d\mu$ almost everywhere for every bounded measurable $f$. Then for any finite measurable partition $\alpha$ and invariant sub-$\sigma$-algebra $\C$,
\[
 \lim_{n\to\infty}\frac{\Info(\alpha^{F_n}\mid\C)(x)}{|F_n|}=h(\alpha\mid\C)
            \quad\text{for }\mu\text{-almost every }x .
\]
\end{lem}
\begin{proof}
Let $K\in\mathcal F(G)$ contain the identity $e$. For any $F\in\mathcal F(G)$ we have
\[
 H_\mu(\alpha^F\mid\C)
 \le |F|\,|K|^{-1}H_\mu(\alpha^K\mid\C)
       +|D_K(F)|H_\mu(\alpha),\qquad
 D_K(F)=\{h\in F:K^{-1}h\not\subseteq F\}.
\]
Indeed, each $h\in F\setminus D_K(F)$ belongs to $|K|$ of the sets $F\cap Kg$, $g\in F$. Add $|K|$ copies of each exceptional singleton. In the chain rule for each member of this cover, condition also on the symbols at all previous positions of $F$ in a fixed order. This can only decrease the conditional entropy, and each term for $F$ now occurs at least $|K|$ times. The inequality follows by invariance. Since $|D_K(F)|\le\sum_{g\in K}|F\setminus gF|$, division by $|F|$ shows that the entropy per site converges to the infimum in the definition of $h(\alpha\mid\C)$ along every \fn\ sequence. Right translation preserves block entropy, so $e\in K$ entails no restriction. This argument also applies to countable partitions of finite entropy.

To prove the lower bound we order $G$ by independent labels uniformly distributed on $[0,1]$. Given the order $\prec$, write $p_g$ for the conditional probability of the symbol observed at $g$ given $\C$ and the symbols at all $h\prec g$. We may obtain jointly measurable versions by conditioning first on finite parts of the past and applying the martingale convergence theorem. Put $J(x)=\E_\prec(-\log p_e(x))$. By right invariance of the distribution of $\prec$, $\E_\prec(-\log p_g(x))=J(gx)$. We claim that
\[
 \int J\,d\mu=h(\alpha\mid\C),\qquad
 \int\exp\left(\sum_{g\in F}J(gx)-\Info(\alpha^F\mid\C)(x)\right)d\mu(x)\le1.
\]
For the first equality, the chain rule for $\alpha^F$ gives a sum of conditional entropies. Each summand is bounded below by the entropy given the whole past and $\C$, and, when $Kg\subset F$, bounded above by the entropy given the past in $Kg$ and $\C$. Average over $\prec$ and divide by $|F|$. The proportion of exceptional $g$ tends to zero along a \fn\ sequence. Letting $K$ increase to $G$ proves the equality by martingale convergence, since the entropy of a distribution on $|\alpha|$ symbols is bounded by $\log|\alpha|$. This is the random order argument for the Kieffer--Pinsker formula \cite{AMR}.

For the inequality let $q_g$ be the conditional probability with the past restricted to $F$. Given $\C$ and the whole past at $g$, the conditional expectation of $q_g/p_g$ is the sum of the $q_g$-probabilities over symbols having positive $p_g$-probability, and hence is at most one. Integrating in reverse order gives $\int\prod_{g\in F}(q_g/p_g)\,d\mu\le1$. Now $\prod_{g\in F}q_g=\mu_x(\alpha^F(x))$ almost everywhere. Jensen's inequality for the average over $\prec$ gives the claim. Consequently, for each $\delta>0$,
\[
 \mu\left\{x:\Info(\alpha^{F_n}\mid\C)(x)
       <\sum_{g\in F_n}J(gx)-\delta |F_n|\right\}\le e^{-\delta |F_n|}.
\]
By the Borel--Cantelli lemma and the pointwise convergence for $J\wedge L$, the lower limit is at least $\int (J\wedge L)\,d\mu-\delta$. Let $L\to\infty$ and $\delta\downarrow0$.

For the upper bound we first consider an arbitrary finite partition $\xi$ without conditioning. The frequencies $\Av_{F_n}\ind_A$ converge to $\mu(A)$ for all $A\in\xi^K$. Given $\delta>0$, the number of $F_n$-names of points whose frequencies differ from these limits by a sufficiently small total error is at most
\[
 \exp\big(|F_n|(H_\mu(\xi^K)/|K|+\delta)\big)
\]
for all sufficiently large $n$. To see this, take one such point for each name and let $\nu$ give equal mass to the chosen points. The covering argument at the beginning of the proof, now without invariance, gives
\[
 H_\nu(\xi^{F_n})\le |K|^{-1}\sum_{g\in F_n}H_{g\nu}(\xi^K)
             +|D_K(F_n)|\log|\xi|.
\]
The left hand side is the logarithm of the number of names. By concavity the average of the entropies on the right is at most the entropy of $\xi^K$ with respect to $|F_n|^{-1}\sum_{g\in F_n}g\nu$. Its distribution on $\xi^K$ is close to that of $\mu$, which proves the estimate by continuity. Among these names those with probability less than $\exp(-|F_n|(H_\mu(\xi^K)/|K|+2\delta))$ have total probability at most $e^{-\delta|F_n|}$. Applying the Borel--Cantelli lemma, taking the infimum over $K$ and letting $\delta\downarrow0$ proves the ordinary formula.

Let $\gamma$ be a finite $\C$-measurable partition. The ratio of the probability of the observed $\alpha^{F_n}$-atom given $\gamma^{F_n}$ to its probability given $\C$ has expectation at most one, as is seen by summing over the atoms conditionally on $\C$. By summability and the ordinary formulas for $\alpha\vee\gamma$ and $\gamma$, almost everywhere we have
\[
 \limsup_n\frac{\Info(\alpha^{F_n}\mid\C)}{|F_n|}
 \le h(\alpha\vee\gamma)-h(\gamma)
 \le |K|^{-1}H_\mu(\alpha^K\mid\gamma^K).
\]
For the second inequality apply the same covering argument to $H_\mu(\alpha^{F_n}\mid\gamma^{F_n})$. If $Kg\subset F_n$ the corresponding term is bounded by $H_\mu(\alpha^K\mid\gamma^K)$, by invariance. The other $o(|F_n|)$ terms are at most $|K|\log|\alpha|$ each, and the exceptional singletons contribute $o(|F_n|)$. Divide by $|F_n|$ and take the limit. For fixed $K$ let $\gamma$ increase through finite partitions generating $\C$ modulo null sets, and then take the infimum over $K$.
\end{proof}

To apply Lemma~\ref{basic} to the differences $S_{i,r}$, we need to compare the information of a join with the sum of the individual information functions.
For a finite-valued vector $U=(U_1,\ldots,U_k)$ write
$D_U=\sum_i I(U_i\mid\C)-I(U\mid\C)$. If $V_i$ is a function of $U_i$, then
\begin{equation}\label{defects}
 \E e^{-D_V}\le1,\qquad \E e^{D_V-D_U}\le1 .
\end{equation}
In fact, condition on $\C$ and let $p$ be the distribution of $U$ and $q$ the product of its marginals. Their images under the coordinate maps are $p_V,q_V$. The first conditional expectation is $\sum_{p_V(v)>0}q_V(v)$. The second is bounded by $\sum_{p_V(v)>0}(p_V(v)/q_V(v))q_V(v)=1$ by dropping the restriction to $u$ with $p(u)>0$ in each fiber.

\begin{prop}\label{representative}
Suppose that $(\Pb)$ holds. Let $\alpha_1,\ldots,\alpha_k$ be finite measurable partitions of an ergodic system and let $\C$ be an invariant sub-$\sigma$-algebra. Then almost everywhere
\[
 \lim_{r\to\infty}\frac{\Info(\Q_r\mid\C)}{t_r}
   =\liminf_{n\to\infty}\frac{\Info(\Q_n\mid\C)}{t_n}=H_c,
\]
where $r$ runs through the representatives in \eqref{near}. If in addition $(\Ds)$ holds, the limit along the whole sequence exists and equals $H_c$.
\end{prop}
\begin{proof}
If $c_i>0$, the translation error of $S_{i,r}$ is bounded by the sum of the two adjacent translation errors. Since $|S_{i,r}|/t_r\to c_i$, these sets form a \fn\ sequence after omission of finitely many terms. Subtracting the two sums gives convergence of their averages, and \eqref{near} gives summability. We may therefore apply Lemma~\ref{basic}. If $c_i=0$, there are only $\exp(o(t_r))$ possible names for any fixed finite partition. In each conditional measure the atoms of mass less than $e^{-\delta t_r}$ have total mass at most $\exp(o(t_r)-\delta t_r)$. Thus in this case the information divided by $t_r$ tends to zero almost everywhere.
Take $U_i$ equal to the $\beta_1$-name on $S_{i,r}$ and $V_i$ equal to the $\beta_i$-name there. The joint names correspond to $\beta_1^{F_{k,r}}$ and $\Q_r$, respectively. By Lemma~\ref{basic},
\[
 D_U/t_r\longrightarrow \left(\sum_i c_i-b_k\right)h(\beta_1\mid\C)=0 .
\]
Applying \eqref{defects} and Markov's inequality to $-D_V$ and $D_V-D_U$, we obtain $D_V/t_r\to0$ almost everywhere by \eqref{near}. The preceding estimates for the $V_i$ give the limit $H_c$ on the representatives. This proves the full assertion under $(\Ds)$, since we can then take identical tuples with $t_r/t_n\to1$.

For the lower estimate let $r=r(n)$ and take the partition
$\mathcal R_n=\bigvee_i\alpha_i^{F_{i,r}\cap F_{i,n}}$. For a fixed $r$, all these partitions are obtained by deleting at most $d_r=o(t_r)$ of the $M_r=\sum_i|F_{i,r}|=O(t_r)$ labeled positions. The number of deletion patterns is at most $\sum_{l\le d_r}\binom{M_r}{l}=\exp(o(t_r))$. Each atom after deletion is a union of at most $m^{d_r}$ original atoms, with $m=\max(2,\max_i|\alpha_i|)$. For each such partition $\mathcal R$, summation over the atoms inside each fiber gives
\[
 \E\exp\big(\Info(\Q_r\mid\C)-\Info(\mathcal R\mid\C)\big)
 \le m^{d_r}.
\]
By summing over the deletion patterns we see that the probability of losing more than $\delta t_r$ for even one of them is at most $\exp(-\delta t_r+o(t_r))$. This bound is summable over the representatives. Since $\Q_n$ refines $\mathcal R_n$, we obtain the required lower bound on the whole sequence. The reverse inequality for the lower limit follows by taking the subsequence of representatives.
\end{proof}

\begin{prop}\label{loss}
With the hypotheses and notation of Proposition~\ref{representative}, let $A_n$ and $T_n$ denote the vectors of symbols at the respective positions
\[
 \{(i,g):g\in F_{i,n}\setminus F_{i,r(n)}\},\qquad
 \{(i,g):g\in F_{i,n}\cap F_{i,r(n)}\}.
\]
Then almost everywhere
\[
       t_n^{-1}\Info(\Q_n\mid\C)(x)=H_c+
                   t_n^{-1}\Info(A_n\mid T_n,\C)(x)+o(1).
\]
In particular, under $(\Pb)$ the ordinary Shannon--McMillan--Breiman formula holds for all ergodic actions and finite partitions if and only if $t_n^{-1}\Info(A_n\mid T_n)\to0$ almost everywhere for all such actions and partitions.
\end{prop}
\begin{proof}
By the preceding estimate and monotonicity,
$I(T_n\mid\C)=I(\Q_{r(n)}\mid\C)+o(t_n)$ almost everywhere along the whole sequence. The assertion follows from the chain rule. Although $A_n$ has only $o(t_n)$ entries, its conditional information given $T_n$ alone need not be $o(t_n)$.
\end{proof}

\subsection{Local entropy}

Wang \cite[Theorems~3.6 and~3.7]{Wa} states the relative Shannon--McMillan--Breiman and Brin--Katok formulas for tempered sequences with $|F_n|/\log n\to\infty$ and cites a preprint by Dou, Wang and Zhou (reference~7 in \cite{Wa}).
\begin{thm}\label{equiv}
The following assertions for a fixed array are equivalent.
\begin{enumerate}
\item All levels satisfy $(\Pb)$.
\item For every ergodic action and all finite observations, the lower normalized information is $H_c$ almost surely.
\item For every tower of compact metric systems and every ergodic invariant measure the lower local entropy is $h_c(\mu)$ almost surely.
\end{enumerate}
In (2) and (3) one may also require the respective formulas for every $G$-invariant sub-$\sigma$-algebra, using $\mu_x$ for balls. The full ordinary information formula for every ergodic action and finite observations is equivalent to the full unconditional local formula for every such tower and ergodic invariant measure. It suffices to test the local assertions on finite alphabet subshifts with one-block maps.
\end{thm}
\begin{proof}
By Proposition~\ref{representative}, (1) implies (2), also conditionally. We first prove (3) under (1). Choose finite Borel partitions of the factors with arbitrarily small diameters and null boundaries for the projected measures. Starting from $X_k$, refine each partition by the inverse image of the next one. Denote the resulting partitions by $\xi_i$ and put $\alpha_i=\tau_i^{-1}\xi_i$. Then $\beta_i=\alpha_i$ and $H_c$ tends to $h_c(\mu\mid\C)$ as the diameters tend to zero, including the case of infinite entropy. Indeed, for every finite partition $\zeta$ of $X_i$,
\[
 h(\tau_i^{-1}\zeta\mid\C)\le h(\alpha_i\mid\C)
                       +H_{(\tau_i)_*\mu}(\zeta\mid\xi_i),
\]
and the last term tends to zero by approximating the atoms from within by disjoint compact sets. If the diameters are less than $r$, we have $\Q_n(x)\subset B_n(x,r)$. Hence Proposition~\ref{representative} gives the upper estimate for the lower local entropy, and also for the upper local entropy under $(\Ds)$.

For the reverse bound fix one stage of partitions. Use $p$ for a representative index and $n$ for any index represented by $p$. Write $m_p=|F_{k,p}|$, $H=H_c$, and let $M\ge2$ bound all alphabet sizes. Given $\delta>0$ choose $\rho>0$ so small that
\[
 \sum_{l\le \rho m_p}\binom{m_p}{l}(M-1)^l\le e^{\delta t_p}
\]
for all large $p$, by the binary entropy estimate. Here we use $\binom{m}{l}\le e^{m H_2(l/m)}$, where $H_2(t)=-t\log t-(1-t)\log(1-t)$ with $0\log0=0$. Take $r>0$ with
$\mu(U_i)<\rho/4$ for every $i$, where
$U_i=\{x:B_{d_i}(\tau_i x,r)\not\subseteq \xi_i(\tau_i x)\}$.
The boundaries are null, so this is possible. By $(\Pb)$ and subtraction of successive sums,
\[
 m_p^{-1}\sum_i\sum_{g\in S_{i,p}}\ind_{U_i}(gx)
 \longrightarrow b_k^{-1}\sum_i c_i\mu(U_i)<\rho/4 .
\]
In addition at most $\sum_i|F_{i,p}\setminus F_{i,n}|=o(t_p)$ positions used by $\Q_p$ may be missing at the corresponding levels of $n$. For almost every $x$ and all sufficiently large $p$, all $y\in B_n(x,r)$ consequently differ from $x$ in at most $\rho m_p$ positions in the $\Q_p$-name, simultaneously for all $n$ represented by $p$.

In each conditional measure, at most $e^{(H-3\delta)t_p}$ atoms of $\Q_p$ have mass greater than $e^{-(H-3\delta)t_p}$. The conditional mass of the union of neighboring atoms of mass at most $e^{-(H-\delta)t_p}$ is bounded by
\[
 e^{(H-3\delta)t_p}e^{\delta t_p}e^{-(H-\delta)t_p}=e^{-\delta t_p}.
\]
Indeed, each of the larger atoms has at most $e^{\delta t_p}$ neighbors, where two names are neighbors if they differ in at most $\rho m_p$ places. The estimate applies in almost every conditional measure since the conditional probabilities of the countably many atoms are constant almost everywhere on the corresponding fibers. Integrating and using \eqref{near}, we can apply the Borel--Cantelli lemma over $p$. By Proposition~\ref{representative}, the atom of $x$ has mass at most $e^{-(H-\delta)t_p}$ eventually. Thus no atom of mass greater than $e^{-(H-3\delta)t_p}$ meets $B_n(x,r)$ and $\mu_x(B_n(x,r))\le e^{-(H-4\delta)t_p}$. Since $t_p/t_n\to1$, letting $\delta\downarrow0$ through a sequence and then refining the partitions proves the reverse estimate.

The same inclusion of atoms in balls gives the upper local bound whenever the full ordinary information formula holds. Conversely, given $\alpha_1,\ldots,\alpha_k$, take as $X_i$ the support of the joint symbolic process of $\alpha_i,\ldots,\alpha_k$, with the projections omitting the first coordinate. Its measure-theoretic entropy is $h(\beta_i)$. In fact the partition at $e$ generates, every fixed finite window containing $e$ has the same entropy rate by the \fn\ property, and these windows approximate all finite partitions in entropy. For small $r$ membership in $B_n(x,r)$ implies agreement of all the symbols defining $\Q_n(x)$. The full local formula therefore gives the required upper information bound.

We prove necessity of (1) by constructing a finite partition for which both lower formulas fail. Consider first a single sequence $\{F_n\}$ and, for $0<a<1$, put
\[
 R_a(A)=\{g:\ |F_ng\cap A|>a|F_n|\text{ for some }n\}.
\]
If $|R_a(A)|\le C_a|A|$ for every finite $A$ and all $a$, then $(\Pb)$ holds. In fact for an event $B$ one has
\[
 \mu\{\sup_n\Av_{F_n}\ind_B>a\}\le C_a\mu(B).
\]
To see this, restrict to $n\le m$, take $K=\{e\}\cup\bigcup_{n\le m} F_n$, and apply the inequality to $\{h\in KL:hx\in B\}$ counting starting points in $L$. Integrate, divide by $|L|$, let $L$ run along a left \fn\ sequence and then let $m\to\infty$. For $0\le v\le1$ and $p=\int v\,d\mu$ in an ergodic system, $\Av_Dv\to p$ in $L^2$ along a \fn\ sequence, by the mean ergodic theorem. For fixed finite $D$, $\|\Av_{F_n}(\Av_Dv-v)\|_\infty\to0$ by left invariance of the sets in the limit. Apply the maximal estimate to $\{|\Av_Dv-p|>a\}$ and use $|\Av_Dv-p|\le a+\ind_{\{|\Av_Dv-p|>a\}}$. The measure of $\{\limsup_n|\Av_{F_n}v-p|>2a\}$ tends to zero in this bound.

Suppose $(\Pb)$ fails. There is a subsequence indexed by $J$ still failing $(\Pb)$ with $\sum_{n\in J}e^{-C|F_n|}<\infty$ for some $C>0$. Indeed, if the conclusion of Lemma~\ref{net} holds in every dyadic interval for every fixed separation fraction, use \eqref{near} with one sequence. The averages of each bounded function on corresponding sets differ uniformly by $o(1)$. Otherwise choose exactly $\lfloor e^{aR}\rfloor$ separated sets in each of infinitely many dyadic ranges for a fixed $a>0$. Lemma~\ref{net} applied to this subsequence rules out $(\Pb)$, while any $C>a$ suffices.
By the preceding maximal argument the ratios $|R_a(A)|/|A|$ are unbounded for some $a$ on this subsequence. They remain unbounded on every tail, since for one $F_n$ summing $|F_ng\cap A|$ over $g$ gives $|F_n|\,|A|$, so there are at most $|A|/a$ qualifying translates. For $0<\eta<a$ choose finite nonempty $A_j$ such that the qualifying translates $H_j$ for $n\in J$, $n\ge j$, satisfy $|A_j|/|H_j|<\eta2^{-j}$. Each $H_j$ is finite by $|F_n|\to\infty$. Take independent Bernoulli subsets $D_j$ of $G$ with site probabilities $1/|H_j|$. With shift $(gx)_h=x_{hg}$, let $B$ be the event $e\in\bigcup_j A_jD_j$. Then $\mu(B)<\eta$, and $\ind_B(gx)$ indicates $g\in\bigcup_j A_jD_j(x)$. The independent events $D_j\cap H_j^{-1}\ne\varnothing$ have probabilities at least $1-e^{-1}$. Each gives $|F_n\cap A_j h^{-1}|>a|F_n|$ for some $h^{-1}\in D_j$, $h\in H_j$ and some $n\in J$, $n\ge j$. Consequently almost surely $\Av_{F_n}\ind_B>a$ infinitely often on $J$.

At $g$ output a zero when $gx\in B$ and an independent uniform symbol in $\{1,\ldots,q\}$ otherwise, using another independent Bernoulli field. This gives an ergodic finite-alphabet process, of entropy at least $(1-\eta)\log q$ by conditioning on the mask. Infinitely often its $F_n$-name has at most $(1-a)|F_n|$ nonzero symbols. For every fixed finite $K\ni e$ the number of possible $KF_n$-names under this restriction is at most
\[
 2^{|F_n|}q^{(1-a)|F_n|}(q+1)^{|KF_n\setminus F_n|}.
\]
Choose $q$ sufficiently large and then $s$ so that
\[
        \log2+(1-a)\log q+C<s<(1-\eta)\log q .
\]
The total measure of the above atoms of mass less than $e^{-s|F_n|}$ is summable on $J$, since $|KF_n\setminus F_n|=o(|F_n|)$. It follows that the lower information per site is at most $s$ for $K=\{e\}$ and for each fixed $K$. Agreement on $KF_n$ for a sufficiently large finite window $K$ implies membership in the required Bowen ball. A countable exhaustion by such windows thus gives the same bound for the lower local entropy. If (1) fails at level $i$, take the other partitions trivial. For the local formula use this shift and identity maps up to level $i$, followed by one-point systems. Both rates are multiplied by $b_i>0$. This proves necessity as well as the equivalence of the full ordinary formulas.
The construction also proves necessity of the finite-set inequalities $|R_a(A)|\le C_a|A|$ for $(\Pb)$. If the ratios are unbounded for some $a$, the construction of $B$ on the original sequence already contradicts $(\Pb)$.
\end{proof}

\section{Packing topological pressure}\label{sevgap}

For the factor maps and the sets $F_{i,n}$ in Section~\ref{proofbase}, let
\[
 \rho_n(x,y)=\max_{i\le k}\max_{g\in F_{i,n}}
          d_i(g\tau_i x,g\tau_i y),\qquad
 \Phi_n(x)=c_1^{-1}\sum_{g\in F_{1,n}} f(gx),\qquad f\in C(X_1,\R).
\]
Then $B_n(x,\epsilon)$ is the open ball in the metric $\rho_n$. Denote the corresponding closed ball by $\overline B_n(x,\epsilon)$. For one level with $t_n=|F_n|$ we have $\rho_n=d_{F_n}$ and $\Phi_n=f_{F_n}$. Since the normalizing constants need not be integers, we put
\[
 \begin{split}
 N_m&=\#\{(F_{1,n},\ldots,F_{k,n}):m\le t_n<m+1\},\\
 \kappa&=\limsup_{m\to\infty}m^{-1}\log(1+N_m)\in[0,\infty].
 \end{split}
\]
Each tuple is counted once in each interval in which it occurs. Note that $\kappa=0$ if and only if $(\Ds)$ holds at every level. Indeed, $|F_{i,n}|$ is eventually between two positive constant multiples of $t_n$. Thus the product of the counts at the individual levels bounds $N_m$, and conversely the number of distinct sets at any level in $[R,2R)$ is at most the sum of the $N_m$ over $O(R)$ unit intervals of comparable size.
Let $Z\subset X_1$, $s\in\R$ and $\epsilon>0$. As in \cite{DCZ}, put
\[
 \begin{split}
 M^P(N,s,Z,\epsilon)&=\sup\sum_i \exp(-s t_{n_i}+\Phi_{n_i}(x_i)),\\
 M^P(s,Z,\epsilon)&=\lim_{N\to\infty}M^P(N,s,Z,\epsilon),\\
 \mathcal M^P(s,Z,\epsilon)&=\inf\left\{\sum_{i=1}^\infty M^P(s,Z_i,\epsilon):
                                    Z\subseteq\bigcup_{i=1}^\infty Z_i\right\}.
 \end{split}
\]
The supremum is taken over all finite or countable pairwise disjoint families $\{\overline B_{n_i}(x_i,\epsilon)\}$ with $x_i\in Z$ and $n_i\ge N$. The first limit exists by monotonicity in $N$. The packing topological pressure of $Z$ and the upper local pressure of $\nu\in M(X_1)$ are given by
\[
 \begin{split}
 P^P(Z,f)&=\lim_{\epsilon\downarrow0}\inf\{s:\mathcal M^P(s,Z,\epsilon)=0\},\\
 \overline P_\nu(x,f)&=\lim_{\epsilon\downarrow0}\limsup_{n\to\infty}
        \frac{-\log\nu(B_n(x,\epsilon))+\Phi_n(x)}{t_n}.
 \end{split}
\]
When $f=0$ we write $h^{P}_{\rm top}(Z)=P^P(Z,0)$ and $\overline h_\nu(x)=\overline P_\nu(x,0)$. For a nonempty Borel set $Z$ put
\[
 \mathcal V(Z,f)=\sup\left\{\int\overline P_\nu(x,f)\,d\nu(x):
              \nu\in M(X_1),\ \nu(Z)=1\right\}.
\]

\begin{thm}\label{sevgapthm}
For every such array of left \fn\ sequences, every compact metric tower and every nonempty Borel set $Z$,
\begin{equation}\label{sevbound}
           P^P(Z,f)\le\mathcal V(Z,f)\le P^P(Z,f)+\kappa .
\end{equation}
In fact $\overline P_\nu(x,f)\le P^P(Z,f)+\kappa$ for $\nu$-almost every $x$ whenever $\nu(Z)=1$. For every fixed array there is a tower of full shifts over finite alphabets, a compact subset $Z$ and a probability $\nu$ with $\nu(Z)=1$ such that
\[
               h^{P}_{\rm top}(Z)=0,\qquad \overline h_\nu(x)=\kappa
                          \quad\text{for }\nu\text{-almost every } x\in Z .
\]
Here one can take $\nu$ with support $Z$, and $\kappa=\infty$ is allowed. One can also attain the same loss with $h^{P}_{\rm top}(Z)=b_1\log2>0$. In particular the universal equality with the supremum of integrated upper local pressures, even if required only when $P^P(Z,f)>\|f\|_\infty$, is equivalent to $(\Ds)$ at all levels.
\end{thm}

\begin{proof}[Proof of the inequalities in \eqref{sevbound}]
The local pressures are measurable by integration of the indicators of balls. Since $|\Phi_n|\le C t_n$ for some $C$, singleton packings show that $P^P(Z,f)\ge-C$. We first prove the upper bound, assuming $P^P(Z,f)$ and $\kappa$ finite. Take $a>P^P(Z,f)$ and $b>a+\kappa$. Given $\epsilon>0$, choose a countable cover $\{Z_i\}$ of $Z$ with $M^P(a,Z_i,\epsilon)<\infty$ for every $i$. Then $M^P(N,a,Z_i,\epsilon)\le C_i$ for all sufficiently large $N$.
Fix $i$ and one of the $N_m$ tuples, with $m$ large. Consider those $x\in Z_i$ for which some index $n$ of this tuple in $[m,m+1)$ satisfies
\[
            \nu(B_n(x,3\epsilon))<\exp(-b t_n+\Phi_n(x)).
\]
All these indices give the same metric. Take a maximal disjoint family of closed $\epsilon$-balls with these centers, choosing for each center one such $n$. The family is finite by compactness and the open balls of radius $3\epsilon$ cover the centers under consideration. Their total measure is at most $C_i e^{-(b-a)m}$. It follows that the outer measure of the exceptional set at $m$, with all tuples included, is at most $C_i N_m e^{-(b-a)m}$. This is summable in $m$. Taking a countable union over $i$ and letting $\epsilon$ decrease to zero through a sequence, we get $\overline P_\nu(x,f)\le b$ almost everywhere if $\nu(Z)=1$. Let $b\downarrow a+\kappa$ and $a\downarrow P^P(Z,f)$.

We next prove the first inequality. Fix $s<P^P(Z,f)$ and choose $\epsilon>0$ and $u>s$ such that $\mathcal M^P(u,Z,\epsilon)>0$. As in the proof of the packing variational principle in \cite{FHu}, let $\pi:\N^\N\to Z$ be a continuous surjection, which exists since $Z$ is nonempty and Borel. We construct a probability measure on $Z$. We shall require disjointness of packing balls only among those obtained from the same set at the preceding step.
Start with $A=Z$, the open set $X_1$ and the empty prefix in $\N^\N$. At each step $A$ lies in the current open set and in the image of the cylinder specified by its prefix, and $\mathcal M^P(u,A,\epsilon)>0$. From $A$ remove its intersections with all members of a countable base for which the intersection has zero outer value. By countable subadditivity the remainder has positive outer value and so does its intersection with each neighborhood of any of its points. For arbitrarily late indices we can choose a finite disjoint family $\{\overline B_{n_i}(x_i,\epsilon)\}$ centered in the remainder such that
\[
                   \sum_i w_i\ge1,\qquad
                   w_i=\exp(-s t_{n_i}+\Phi_{n_i}(x_i)).
\]
Indeed, the supremum on every tail at $u$ is bounded below by a positive number. Replacing $u$ by $s$ increases all terms by a factor at least $\exp((u-s)\inf_{n\ge N}t_n)$. Divide the mass assigned to $A$ among these centers in the proportions $w_i/\sum_i w_i$, starting with mass one.

At the $l$th step let $p_l$ be the number of sets $A$ to be treated. Use indices greater than all preceding ones with $t_{n_i}\ge T_l$, where $p_l e^{-T_l/l}\le2^{-l}$. Choose an open neighborhood of each $x_i$ whose closure lies in the current open set, has diameter at most $2^{-l}$ in the original metric, and satisfies
\[
     \rho_{n_i}(x_i,y)<\epsilon/4,\qquad
     |\Phi_{n_i}(x_i)-\Phi_{n_i}(y)|\le1
\]
there. The closures for the same $A$ are disjoint. Intersect the remainder with this neighborhood and the image of a cylinder obtained by extending the prefix by one digit. Some choice of the digit leaves positive outer value by countable subadditivity. This gives the sets for the next step.

Each infinite branch determines a point $y$ in the nested closures. Taking preimages of points in the successive sets gives a sequence converging to the infinite code of the branch. By continuity of $\pi$ we have $y\in Z$. Denote the resulting image probability by $\nu$. Let $v_i$ be the mass assigned to the $i$th child of a fixed $A$. Then $v_i\le w_i$. The ball $\overline B_{n_i}(x_i,\epsilon)$ may meet branches coming from another parent. Nevertheless, since the balls for this $A$ are disjoint,
\[
 \sum_{\{i:\,\nu(\overline B_{n_i}(x_i,\epsilon))>e^{t_{n_i}/l}v_i\}}v_i
 \le e^{-T_l/l}\sum_i\nu(\overline B_{n_i}(x_i,\epsilon))
 \le e^{-T_l/l}.
\]
Summing over the $p_l$ parents gives at most $2^{-l}$. Hence almost every branch eventually avoids all these exceptional children. As $B_{n_i}(y,\epsilon/2)\subseteq\overline B_{n_i}(x_i,\epsilon)$ along such a branch,
\[
 \frac{-\log\nu(B_{n_i}(y,\epsilon/2))+\Phi_{n_i}(y)}{t_{n_i}}
                 \ge s-\frac1l-\frac1{t_{n_i}} .
\]
Thus $\mathcal V(Z,f)\ge s$. Letting $s$ increase to $P^P(Z,f)$ proves the inequality.
\end{proof}

To obtain equality in the estimate for the difference, we need a partition of $G$ on whose elements we can prescribe constant symbols. For a partition $\mathcal L$ of $G$ into finite sets let $\mathcal L(F)$ denote the family of elements meeting $F$ and let $[F]_{\mathcal L}$ be their union.
\begin{lem}\label{sevcells}
There is one partition $\mathcal L$ into finite sets such that, uniformly over the finitely many levels,
\[
       |\mathcal L(F_{i,n})|=o(t_n),\qquad
       |[F_{i,n}]_{\mathcal L}\setminus F_{i,n}|=o(t_n).
\]
At interval $m$ any one tuple of families $\big(\mathcal L(F_{i,n})\big)_i$ comes from at most $\exp(o(m))$ distinct original tuples, with a uniform error.
\end{lem}
\begin{proof}
Construct successively coarser partitions $\mathcal L_a$, starting with singletons at $a=0$, with cell sizes between $2^a$ and a finite $B_a$ and with $xy^{-1}$ in a finite set $D_a$ whenever $x,y$ lie in one cell. Given $\mathcal L_a$ take a symmetric finite set $Q$ of more than $B_a$ elements. Join distinct cells if some $x,y$ in them satisfy $xy^{-1}\in Q$. This graph has bounded degree and no isolated vertices, since $Qy$ cannot fit in one cell. Take a maximal matching and attach each unmatched vertex to one neighboring matched pair. This gives disjoint groups of at least two and boundedly many cells. Their unions have bounded cardinalities and a finite difference set, by following paths of at most three edges within a group and using $D_a$ inside cells. This proves the induction.

Choose strictly increasing integers $n_a$ so that $|D_a F_{i,n}\setminus F_{i,n}|\le t_n/a$ for all $n\ge n_a$, $a\ge1$. Let $B'_0=\varnothing$. Choose increasing finite sets $B'_a$, each a union of cells of $\mathcal L_a$, containing $B'_{a-1}$, the first $a$ elements of an enumeration of $G$ and all $F_{i,n}$ with $n<n_{a+1}$. In $B'_a\setminus B'_{a-1}$ use the nonempty restrictions of the cells of $\mathcal L_a$. This is the required partition $\mathcal L$. Indeed every cell outside $B'_h$ is a union of cells of $\mathcal L_h$ and has size at least $2^h$. For $n_a\le n<n_{a+1}$ every cell meeting $F_{i,n}$ lies in a cell of $\mathcal L_a$, so the saturation adds at most $t_n/a$ sites. The number of elements of $\mathcal L$ meeting $F_{i,n}$ is at most
\[
              |B'_h|+2^{-h}(|F_{i,n}|+t_n/a).
\]
First take the upper limit in $n$ after division by $t_n$ and then let $h\to\infty$. Given the families $\mathcal L(F_{i,n})$, each original set is obtained from its known saturation of size $O(m)$ by deleting $o(m)$ sites. The binomial bound gives the last assertion.
\end{proof}

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{sevgapthm}]
Let $X_i=(\{0,1\}^{k-i+1})^G$ with coordinates numbered $i,\ldots,k$, and let $\pi_i$ omit coordinate $i$. On each of the $k$ coordinates of $X_1$ we shall use configurations constant on the elements of $\mathcal L$. If $\kappa=0$, take the point mass at the zero configuration. Suppose $\kappa>0$ and choose integers $m$ tending to infinity such that $\log N_m/m\to\kappa$. By passing to a subsequence we may assume that the number of elements of $\mathcal L$ meeting any set in the earlier chosen intervals is $o(m)$. Omit all these elements from the families $\mathcal L(F_{i,n})$ in the current interval. By Lemma~\ref{sevcells}, the multiplicity before this omission is at most $\exp(o(m))$ and the omission increases it by at most $2^{k\,o(m)}$. Fixing the number of remaining elements separately in each coordinate costs at most a polynomial factor. We are left with $Q_m$ distinct tuples such that
\[
                  \frac{\log Q_m}{m}\longrightarrow\kappa .
\]
Choose one original index for each of them. Before passing to the next interval, exclude every element met in the current interval, including those in tuples that were not retained.

Independently for each chosen $m$, choose one of the $Q_m$ tuples with equal probabilities. In coordinate $i$ put the symbol one on the new elements of its $i$th family and zero on the other new elements. Put zero on all unused elements. This defines a continuous mapping from a product of finite spaces to $X_1$. Its compact image $Z$ is the support of the image measure $\nu$. For the index $n$ of the chosen tuple a sufficiently small ball requires agreement on $F_{i,n}$ in coordinate $i$ for every $i$. In particular every chosen element must carry a one. Since the cardinalities were fixed separately in each coordinate, the tuple is uniquely determined. The ball therefore has measure at most $1/Q_m$. This proves $\overline h_\nu(x)\ge\kappa$ on $Z$.

To estimate the packing entropy, give the elements of $\mathcal L$ independent fair binary symbols in each coordinate and denote this auxiliary probability by $\lambda$. Given $\epsilon>0$, take a finite window $E\ni e$ such that agreement on $EF_{i,n}$ in coordinate $i$ for all $i$ implies membership in $B_n(x,\epsilon)$, using the nesting of the $F_{i,n}$. These windows meet only $o(t_n)$ elements in total, by Lemma~\ref{sevcells} and $|EF_{i,n}\setminus F_{i,n}|=o(t_n)$. Thus $\lambda(B_n(x,\epsilon))\ge\exp(-o(t_n))$ uniformly for $x\in Z$. For every $s>0$ the sum of the weights of a disjoint packing is bounded by $\sup_{n\ge N}\exp(-st_n+o(t_n))$, since the sum of the $\lambda$-measures is at most one. This proves $h^{P}_{\rm top}(Z)=0$. By \eqref{sevbound} we obtain $\overline h_\nu(x)=\kappa$ almost everywhere.

Finally take an additional independent fair binary full shift on the first level only, and the product of $Z$ with this entire shift. The same window argument for the comparison probability costs at most a further $(b_1\log2+o(1))t_n$. Thus the packing entropy is at most $b_1\log2$. In any countable cover some member has positive outer product probability. At a sufficiently small fixed radius, distinct words on the added coordinate on $F_{1,n}$ give disjoint closed balls. The cover member meets at least its outer probability times $2^{|F_{1,n}|}$ such words for every $n$. This gives the reverse packing inequality. Under the product with $\nu$ the added coordinate contributes $b_1\log2$ to the upper local entropy, by the identity coordinate and the same fixed-window estimate. This proves attainment also at positive entropy.
\end{proof}

\subsection{Ergodic measures}
Define $\Delta_{\rm all}$ and $\Delta_{\rm erg}$ as in the introduction, now using $B_n$ and $t_n$ and taking the supremum over all sequences of factor maps. We have proved $\Delta_{\rm all}=\kappa$. For ergodic measures the corresponding supremum has the following expression.

\begin{thm}\label{severggap}
If $(\Pb)$ holds at every level, then
\[
 \Delta_{\rm erg}
   =\sup_{\mu,\alpha_1,\ldots,\alpha_k}
      \int\left(\limsup_n \frac{\Info(\Q_n)(x)}{t_n}-H_c\right)d\mu(x),
\]
where the supremum on the right is over ergodic actions and finite partitions, without conditioning. Equivalently the integrand can be replaced by
$\limsup_n t_n^{-1}\Info(A_n\mid T_n)(x)$ as in Proposition~\ref{loss}. On the left it suffices to use full shifts with the successive coordinate projections.
\end{thm}
\begin{proof}
We first show that $h^{P}_{\rm top}(Z)\ge h_c(\mu)$ for every full measure Borel set. Take $0<s<h_c(\mu)$ and choose finite partitions on the factors with null boundaries such that the pullbacks $\alpha_i$ give $H_c>s+3\gamma$ for some $\gamma>0$. Indeed finite partitions by continuity sets approximate any finite partition in conditional entropy, by regularity and finite unions of balls of null boundary. The chain rule bounds the loss of entropy rate by that one-site error, and $\beta_i$ refines $\alpha_i$. Fix $\theta>0$ so small that changing $\theta t_n$ letters among the $O(t_n)$ labeled positions gives at most $e^{\gamma t_n}$ words eventually, by the binomial bound. For $\epsilon$ small, on each factor the points whose $3\epsilon$-neighborhood is not contained in their atom have arbitrarily small measure. This follows by continuity from above off the boundaries.

By $(\Pb)$ and Proposition~\ref{representative} there is a measurable set $B\subset Z$ of positive measure and an index $r_0$ such that at every representative $r\ge r_0$ each point of $B$ has fewer than $\theta t_r$ exceptional positions in total and its name has mass at most $e^{-(s+2\gamma)t_r}$. Hence for $x\in B$ the mass of $B\cap B_r(x,3\epsilon)$ is at most $e^{-(s+\gamma)t_r}$. In any countable cover some member meets $B$ in a set of positive outer measure. At each late representative a maximal disjoint closed $\epsilon$-packing centered in that intersection covers it upon enlargement to open $3\epsilon$-balls. Thus its packing sum at exponent $s$ tends to infinity. This proves the assertion, including the case of infinite entropy. For zero entropy use nonnegativity. In particular $h_c(\mu)$ is finite in the supremum.
On the factors take finite partitions of successively smaller diameters, pulling each back to $X_1$. At diameter below $\epsilon$ their name atoms lie in the open weighted balls. Thus the integral of the fixed-radius upper information of balls minus $h_c(\mu)$ is bounded by the displayed supremum, since $H_c\le h_c(\mu)$. Apply monotone convergence as $\epsilon$ decreases. This proves one inequality.

Conversely, let $\alpha_1,\ldots,\alpha_k$ be finite partitions of an ergodic action. Send each $x$ to the configuration whose $i$th coordinate at $g$ is $\alpha_i(gx)$. Take the full shifts on coordinates $i,\ldots,k$ as the factor spaces and denote the image measure again by $\mu$. A small ball requires agreement of the symbols at the identity, so the upper local entropy is at least the upper information rate of $\Q_n$. It suffices to find a Borel set $Z$ of full measure with $h^{P}_{\rm top}(Z)\le H_c$.
Let $Z$ be the set of points for which the information along the representatives in \eqref{near}, divided by $t_r$, converges to $H_c$. By Proposition~\ref{representative}, $\mu(Z)=1$. Given $\eta>0$, cover $Z$ by the increasing sets on which $\mu(\Q_r(x))\ge e^{-(H_c+\eta)t_r}$ for every representative after a fixed index. Fix one such set and a radius $\epsilon$. As above, agreement on $EF_{i,n}$ in coordinate $i$ for a fixed finite $E\ni e$ suffices for the ball condition. In a disjoint packing collect the centers belonging to the same representative $r$ and having the same $\Q_r$-name. There are at most $e^{(H_c+\eta)t_r}$ such names for each sufficiently large $r$.

Outside the prescribed name each center requires at most $\sum_i|EF_{i,n}\setminus F_{i,r}|=o(t_r)$ further symbols, uniformly over $n$ represented by $r$. Two compatible prescriptions could be extended to a common point of the full shift, which would belong to both balls. Hence the corresponding cylinders on the remaining coordinates are disjoint. Each has probability at least $\exp(-o(t_r))$ for the uniform product measure there. This gives at most $\exp((H_c+\eta+o(1))t_r)$ balls for $r$, including all the indices it represents. For $s>H_c+2\eta$ their total packing weight tends to zero on tails by \eqref{near}. Taking the countable union and letting $\eta\downarrow0$ proves the inequality. The last expression for the integrand follows from Proposition~\ref{loss}.
\end{proof}

By Proposition~\ref{representative} the integrand is nonnegative almost everywhere. Thus $\Delta_{\rm erg}=0$ is equivalent to the ordinary information formula for all ergodic actions and finite partitions, and hence to the full local entropy formula by Theorem~\ref{equiv}. We also remark that the pressure inequalities hold for nonempty analytic sets, using the completion of each measure. Such sets are universally measurable, the continuous surjection used above still exists and the covering argument uses only outer measure.

\section{Relative information}\label{choose}

Assume $(\Pb)$ at each level. For the partitions in Section~\ref{proofbase} let $\Delta_{\rm rel}$ be the supremum, over ergodic actions, finite partitions and invariant sub-$\sigma$-algebras, of
\[
      \int\left(\limsup_n t_n^{-1}\Info(\Q_n\mid\C)-H_c\right)d\mu.
\]
We first show that $\Delta_{\rm rel}\le\kappa$. In choosing the representatives in \eqref{near} we may arrange that equal tuples in the same unit interval have the same representative. Indeed, first choose one index for each such tuple. The corresponding normalizing constants differ by less than one within each interval. For each tuple with $m\le t_n<m+1$, the number of values of $A_n$ in Proposition~\ref{loss} is $\exp(o(m))$, uniformly in the tuple. Given $T_n$ and $\C$, the probability of observing a value of conditional probability less than $e^{-sm}$ is at most $e^{-sm+o(m)}$. Since $\sum_m N_m e^{-sm+o(m)}<\infty$ for $s>\kappa$, the assertion follows from Proposition~\ref{loss} and the Borel--Cantelli lemma. The same proof applies to ordinary information.
For the opposite inequality we shall select many tuples which differ only at a small number of positions. We regard $(i,g)$ and $(i',g)$ as different positions when $i\ne i'$.
\begin{lem}\label{cluster}
Let $0<\gamma<\kappa$ be finite. For arbitrarily large integers $R$ there are $\lfloor e^{\gamma R}\rfloor$ tuples with $R\le t_n<R+1$ and a tuple $(H_1,\ldots,H_k)$ in the same interval such that $\sum_i|F_{i,n}\triangle H_i|=o(R)$ uniformly and the sets
\[
                D_n=\{(i,g):g\in F_{i,n}\setminus H_i\}
\]
are distinct.
\end{lem}
\begin{proof}
Choose intervals with $\log N_R>(\gamma+\delta)R$ for some fixed $\delta>0$. By Lemma~\ref{net} and the choice of representatives, we can divide the tuples into $\exp(o(R))$ classes of diameter $o(R)$ in the sum of the symmetric differences. Choose a largest class and let $(H_1,\ldots,H_k)$ be one of its members. Once $D_n$ is fixed, we recover the tuple by adjoining $D_n$ to the labeled positions of this member and deleting $o(R)$ of its $O(R)$ original positions. There are only $\exp(o(R))$ ways of doing this, giving the required number of distinct $D_n$.
\end{proof}

Let $U$ be the union of all the sets occurring in these tuples, including the $H_i$, and let $N=k|U|$. Then $N\gg R$ and $\log N\le\gamma R+O(\log R)$. Put $d_R=\max_n|D_n|=o(R)$. Fix $0<\eta<1/100$ and choose $K=K(R)\to\infty$ so slowly that $d_Re^K=o(R)$ and $K\le\sqrt{\log R}$. We shall successively restrict the family $\{D_n\}$ according to the outcomes of trials at distinct positions. The following estimate will also be used in the abelian case.

\begin{lem}\label{prune}
There is a successive choice of distinct positions $(i,g)$ and numbers $\ell$ in $\{K(1+\eta)^l:l\ge0\}$, $\ell\le2\log N$, with the following properties. At most $C_\gamma R e^{2\ell}$ trials have parameter at most $\ell$, and all successful positions lie in a common $D_n$. If each trial with parameter $\ell$ succeeds with conditional probability at least $e^{-(1-\eta)\ell}$ given the preceding trials, then the sum $W$ of the parameters at successful positions satisfies $W\le\gamma R$ and
\[
            \Prob\{W\ge (1-2\eta)\gamma R\}\longrightarrow1 .
\]
\end{lem}
\begin{proof}
Order the positions once and for all. Among those not yet considered take the first whose proportion $p$ in the remaining family satisfies $0<p\le e^{-K}$. If there is none, stop. For $p<N^{-2}$ simply discard the members containing the position. Otherwise choose $\ell$ so that $\ell\le-\log p<(1+\eta)\ell$. On success keep the members containing the position, and on failure keep the others. In both cases remove this position from further consideration.

The family remains nonempty. Its logarithmic cardinality decreases by $-\log p$ on success and by $-\log(1-p)$ on failure. Thus $W\le\gamma R$. Each trial of parameter at most $\ell$ decreases it by at least $e^{-2\ell}$, proving the counting assertion. At termination at most $d_R e^K$ positions of positive proportion remain undecided, so the final logarithmic cardinality is $o(R)$. The total decrease from discarding without a trial is at most $2/N$. At a trial of parameter $\ell$ the expected decrease due to failure, conditionally on the past, is at most $2e^{-\ell}$, whereas that due to success is at least $\ell e^{-(1-\eta)\ell}$. The ratio tends to zero uniformly as $K\to\infty$. Summing up to $N$ trials, with zero contributions after stopping, shows that the expected total decrease due to failures is $o(R)$. Since success decreases the logarithm by at most $(1+\eta)\ell$, Markov's inequality gives the assertion.
\end{proof}

\begin{thm}\label{relative}
For every countably infinite amenable group and every array with $(\Pb)$ one has $\Delta_{\rm rel}=\kappa$.
\end{thm}
\begin{proof}
Let $\kappa>0$ and choose the sets of Lemma~\ref{cluster}. At every $(i,g)$ take independent copies of a pair $(L,Y)$, where $\Prob\{L=l\}=c/l^2$ for $l\ge1$ with normalizing constant $c$, and $\Prob\{Y=1\mid L=l\}=e^{-l}$, $Y\in\{0,1\}$. This gives an ergodic Bernoulli action. Let $\C$ be generated by all the first coordinates and let $\alpha_i$ record the second coordinate at $(i,e)$. In Lemma~\ref{prune} declare a trial successful if
\[
             L=\lfloor(1-2\eta)\ell\rfloor,\qquad Y=1 .
\]
Since the position has not been used before, the conditional probability of success is at least $e^{-(1-\eta)\ell}$ for large $K$. Given all the $L$'s the symbols are independent. On the selected tuple the successful positions contribute at least $(1-3\eta)W$ to the conditional information. The other added positions contribute a nonnegative amount.
On the positions in common with $(H_1,\ldots,H_k)$ the information is $H_cR+o(R)$ almost everywhere, uniformly for the selected family. Indeed there is just one reference tuple per chosen interval, so its exponential sums converge. Apply Proposition~\ref{representative} and its deletion estimate to these tuples. The events $W\ge(1-2\eta)\gamma R$ have probabilities tending to one, so their upper limit has measure one. It follows that $\Delta_{\rm rel}\ge(1-3\eta)(1-2\eta)\gamma$. Letting $\eta\downarrow0$ and $\gamma\uparrow\kappa$ proves the assertion, also when $\kappa=\infty$.
\end{proof}

It follows from Proposition~\ref{representative} and Theorem~\ref{relative} that, under $(\Pb)$, the relative information formula holds along the whole sequence for every ergodic action, every choice of finite partitions and every invariant sub-$\sigma$-algebra if and only if $\kappa=0$.

\section{The abelian case}\label{abelian}

In the proof of Theorem~\ref{relative} we knew the conditional probability of a symbol as soon as $L$ was given. For ordinary information the only data available are the elements of the finite partitions visited by the point. We shall construct these partitions on a compact rotation in such a way that agreement on the common part of the name determines sufficiently accurately the probabilities needed on the additional positions.

Suppose that $G$ is abelian. We use additive notation on $G$ and write $gx$ for the action as before. Write $\mathbb T=\R/\Z$ and let $\widehat G=\operatorname{Hom}(G,\mathbb T)$ with the topology of pointwise convergence. This is a compact metrizable group, being closed in $\mathbb T^G$. The characters separate points of $G$. Indeed, a character of a subgroup $D$ extends to $D+\Z g$ by prescribing at $g$ an $m$th root of its value at $mg$, where $m$ is the least positive integer such that $mg\in D$. If there is no such $m$, the value at $g$ is arbitrary. Starting with a cyclic subgroup and exhausting $G$ proves the assertion. Choose a countable dense family in $\widehat G$. Its members still separate points. Let $X$ be the closure of the image of $G$ in the corresponding product of circles and let $\mu$ be Haar probability on $X$. Translation by $G$ is ergodic by density. It has entropy zero, since for a partition obtained by cutting finitely many circles into intervals the number of $F$-names is polynomial in $|F|$, by counting the endpoints of the translated intervals. Such partitions approximate every finite measurable partition in entropy.

\begin{lem}\label{locate}
Let an infinite compact metrizable group $X$ have Haar probability $\mu$ and a compatible bi-invariant metric. There is a Borel set $A$ with $\mu(\partial A)=0$ such that $\mu(A\triangle Au)>0$ for all $u\ne e$. If a countable group acts by translations through a dense homomorphism, then, for any $\rho>0$, agreement of the $\ind_A$-names on any sufficiently late term of a left \fn\ sequence implies that the two points are within $\rho$.
\end{lem}
\begin{proof}
Put $A_0=\varnothing$. At step $i$ choose an open ball $V_i$ around the identity of diameter less than $1/i$ with null boundary and positive measure $v_i$, using radii tending to zero and $v_{i+1}<v_i/100$. Haar measure is nonatomic. Given the current continuity set $A_{i-1}$, take a finite $v_i/16$-net in measure of its right translates. This is possible by continuity of translation in $L^1$. Use translates themselves for the net. Split $V_i$ into the cells induced by this net and take approximately half of each cell to obtain a continuity set $D_i\subset V_i$ with
\[
  \mu(D_i\triangle (V_i\cap B))\ge 7v_i/16
                  \qquad\text{for each net member }B .
\]
Indeed, bisect the cells measurably, approximate their union of halves in measure within $v_i/16$ by a finite union of continuity balls, and intersect with $V_i$. Set $A_i=(A_{i-1}\setminus V_i)\cup D_i$. For $d(e,u)\ge1/i$, $V_i$ and $V_i u$ are disjoint. On $V_i$ the translate $A_i u$ agrees with $A_{i-1}u$, so the discrepancy there is at least $6v_i/16$. Subsequent changes to the discrepancy cost at most $2\sum_{h>i}v_h$. The limiting set, defined arbitrarily at the identity, has boundary in the union of the earlier boundaries and the identity. It has the required property.

For each pair at distance at least $\rho$, an open set of translations sends the two points to opposite interiors, since the boundaries are null. The same is true in a neighborhood of the pair for a smaller open set. Compactness gives a finite list of nonempty open sets. The images of the uniform probabilities on the \fn\ sets converge weakly to Haar measure, by density and uniqueness of invariant probability. Hence every sufficiently late set meets every open set in the list.
\end{proof}

Returning to the rotation, we note that for every continuity set $J\subset X$ the averages of $\ind_J$ converge to $\mu(J)$ uniformly in the starting point. In fact, even if the starting point varies, every limit of the empirical measures is invariant under the dense subgroup and hence is Haar measure.

\begin{proof}[Proof of Theorem~\ref{main}(2) for abelian groups]
By Theorem~\ref{severggap} it suffices to obtain the lower bound for ordinary information. Suppose $\kappa>0$. Fix $0<\gamma<\kappa$ finite and $0<\eta<1/100$. By Lemma~\ref{cluster}, for arbitrarily large $R$ we can choose $\lfloor e^{\gamma R}\rfloor$ tuples in the interval $[R,R+1)$ and a tuple $(H_1,\ldots,H_k)$ in the same interval such that
\[
    \sum_i |F_{i,n}\triangle H_i|=o(R),\qquad
    D_n=\{(i,g):g\in F_{i,n}\setminus H_i\}
\]
with the first estimate uniform in $n$ and the sets $D_n$ distinct. Let $U$ be the union of the $H_i$ and all the $F_{i,n}$ so chosen. As in Lemma~\ref{prune}, take $K=K(R)\to\infty$ with $K\le\sqrt{\log R}$ and $e^K\max_n|D_n|=o(R)$. We shall use the names on $F_{1,n}\cap H_1$ to estimate the measure of the set of points agreeing with $x$ at the successful positions in $D_n$.

\smallskip
\noindent\textit{Step 1. Choice of the parameters.}
First perform the trials in Lemma~\ref{prune} as follows. Once the position and $\ell$ have been determined by the preceding trials, take a fresh uniform random variable on $[0,1]$ and declare success if its value is less than $e^{-(1-\eta)\ell}$. Put
\[
        \omega_R=\E\sum_{\rm successes}\frac{\ell}{\gamma R}\,
                                      \delta_{\ell/R}.
\]
The measures $\omega_R$ have mass at most one and are supported on $[0,D]$, $D=2\gamma+2$. Passing to a subsequence we may suppose they converge weakly. Choose $\theta>0$ such that the limit assigns mass less than $\eta^3$ to $(0,2\theta]$. For every fixed $0<s<\theta$ the closed interval $[s,\theta]$ eventually has mass at most $2\eta^3$. By a diagonal choice there exist $u_R=o(R)$, with $u_R>2\lceil\log R\rceil$, such that
\[
                 \omega_R([u_R/R,\theta])\le 2\eta^3 .
\]
In the interval $[u_R,\theta R)$ we use auxiliary independent trials, omitting their successes in the final estimate. There are at most $2+\lceil\log(D/\theta)/\log(1+\eta)\rceil$ possible parameters $\ell\ge\theta R$, so that for each $i$ we can use a separate binary coordinate for each of these, numbered in increasing order. For $\ell<u_R$ we use just one further binary coordinate for each $i$. The reason for this division is that above $\theta R$ only boundedly many coordinates are needed, while below $u_R$ the total number of characters needed in Step 2 is $o(R)$.

Choose pairwise disjoint open continuity balls $J_j$ in $X$ and compact continuity sets $J'_j\subset J_j$ with positive measure. The first partition also records $\ind_A$ from Lemma~\ref{locate} and two binary functions to be defined on the $J_j$ and set equal to zero elsewhere. For the other binary coordinates just described we add the contributions of successive stages modulo two. Denote their vector at stage $j$ by $B_j$. Its nonzero set will be a continuity set of measure at most
\[
                    a_R=e^{-K(R)/2}.
\]
At stage $j$ choose $R=R_j$ sufficiently large on the above subsequence that $a_{R_j}\le2^{-j}$ and $|U_i|a_{R_j}\le 2^{-j}e^{-R_i^2}$ for $i<j$, where $U_i$ is the union at stage $i$. Hence the sums modulo two are well defined almost everywhere, and
\[
 L_j=\{x:B_h(gx)\ne0\text{ for some }h>j,\ g\in U_j\},
            \qquad \mu(L_j)\le e^{-R_j^2}.
\]
On the common null set of exceptions we use arbitrary values.

Enclose the boundaries of the sets defining $B_1,\ldots,B_{j-1}$ in an open set $V$ with $\mu(V)<\eta^3$. By compactness there is $\rho>0$ such that a displacement of less than $\rho$ preserves all the preceding values at points outside $V$ and takes points of $J'_j$ into $J_j$. Use a translation invariant metric on $X$. By Lemma~\ref{locate}, agreement of the $\ind_A$-names on $F_{1,n}$ implies $d(gx,gx')<\rho$ for all $g\in G$ when $R$ is large enough. Put
\[
                  H=H_1,\qquad H_x=\{g\in H:gx\in J'_j\}.
\]
Uniform convergence on $J'_j$ gives $|H_x|\ge c_jR$ for some $c_j>0$, whereas $|H\setminus F_{1,n}|=o(R)$ uniformly over the chosen family. In all estimates at this stage $j$ and the earlier choices are fixed before $R$ is taken sufficiently large.

\smallskip
\noindent\textit{Step 2. Two functions on $J_j$.}
Put $L=\lceil\log R\rceil$. For $K\le\ell\le L$ use the same $q_0=\lceil CL\rceil$ characters. For each $L<\ell<u_R$ take $q_\ell=\lceil C\ell\rceil$ characters. In this step the index $b$ is either $0$ or one of the latter $\ell$. Write $v_b(x)\in\mathbb T^{q_b}$ for the values of the corresponding characters, regarded as coordinate projections on $X$. Then
\[
 v_b(gx)=v_b(x)+v_b(g).
\]
Since the $\ell$'s increase geometrically, $\sum_b q_b=O_\eta(\log R+u_R)=o(R)$.
Select the characters independently from a finite distribution supported on our countable dense set such that for distinct $g,h\in U$
\[
     \Prob\{\|\chi(g)-\chi(h)\|_{\mathbb T}>1/8\}\ge 1/4 .
\]
For Haar measure on $\widehat G$ the difference is uniform on the circle or on the roots of unity of order $\operatorname{ord}(g-h)\ge2$, by the extension argument. In both cases the probability is at least $1/2$. The desired finite distribution exists by weak approximation and the open-set inequality, for this finite list of pairs.

In each circle take $16$ equal half-open arcs with an independent uniform displacement of the endpoints. Write $z_b(x)$ for the vector of the indices of the arcs containing the coordinates of $v_b(x)$. The induced sets in $X$ have null boundaries almost surely by Fubini's theorem. For distinct $g,h\in U$ the probability that fewer than $q_b/8$ coordinates of $v_b(g)$ and $v_b(h)$ have circular distance greater than $1/8$ is at most $e^{-cq_b}$ for an absolute $c>0$, by the binomial estimate. In all these separated coordinates the arc indices differ after any common translation.
Use the trials of Step 1, independently of the characters and arcs. Let $P_0$ consist of $H$ together with the group elements used in trials with $\ell\le L$. For $L<\ell<u_R$ let $P_\ell$ consist of the group elements used in all trials with parameter at most $\ell$, regardless of their chronological order. Each group element is counted once even if it occurs for several $i$. By Lemma~\ref{prune},
\[
 |P_0|\le |H|+C_\gamma R e^{2L},\qquad
 |P_\ell|\le C_\gamma R e^{2\ell}.
\]
Conditionally on these finite sets the probability of a failure of separation in some $P_b$ is bounded by $\sum_b|P_b|^2 e^{-cq_b}=o(1)$ if $cC>20$. Fix such a $C$.

For later use choose $0<\sigma<1/32$ so small that
\[
 \sum_{i\le \sigma q_\ell}\binom{q_\ell}{i}15^i\le e^{\eta\ell/2}
                  \qquad(\ell>L).
\]
This follows from $q_\ell\le(C+1)\ell$ and $H_2(\sigma)+\sigma\log15\to0$. Choose $0<\tau<1/64$ so small that for a fixed $x$ and each $g$ the probability of more than $\sigma q_\ell/2$ coordinates of $v_\ell(gx)$ lying within $\tau$ of a grid boundary is at most $e^{-q_\ell}$. Indeed the probability for each coordinate is at most $32\tau$ independently, so $2^{q_\ell}(32\tau)^{\sigma q_\ell/2}$ suffices. Thus with probability $1-o(1)$ the indicated boundary count holds simultaneously on all $P_\ell$. For $g\in P_0$ require every coordinate of $v_0(gx)$ to be farther than $1/M$ from its grid boundaries, with $M=\lceil R^{10}\rceil$. The exceptional probability is at most $32|P_0|q_0/M=o(1)$.

Let $\mathcal A_R$ be the family of the sets $F_{1,n}$ under consideration. We shall choose two binary functions on $J_j$ with the following property. For fixed $x$, apart from an event of probability $o(1)$ in our random choices, if $x'$ has the same values as $x$ for $\ind_A$ and these two functions along any one $F\in\mathcal A_R$, then
\begin{align}
 \max_i \|v_0(x)_i-v_0(x')_i\|_{\mathbb T}&\le 1/M,\label{smallread}\\
 \#\{i:\|v_\ell(x)_i-v_\ell(x')_i\|_{\mathbb T}>\tau\}
                         &\le \sigma q_\ell/2\qquad(\ell>L).\label{bigread}
\end{align}
In \eqref{bigread} and in the remainder of this step we consider only $\ell<u_R$. Both estimates are required simultaneously for every such $x'$.

For the first function divide the torus for $v_0$ into boxes of side $1/M$, choosing offsets with null boundaries in $X$. Color the boxes independently with equal probabilities of zero and one. On $J_j$ take the color of the box containing $v_0(x)$. Suppose a vector $v'$ violates \eqref{smallread}. For each $g\in H_x$ the two vectors $v_0(x)+v_0(g)$ and $v'+v_0(g)$ belong to different boxes. On each side the boxes are distinct by the separation on $H$. Join the two boxes for each $g$. The resulting graph has degree at most two, counting multiplicities. Greedily choosing an edge and deleting all incident edges gives at least $|H_x|/3$ disjoint pairs. Thus the probability of color disagreements in fewer than $|H_x|/12$ pairs is at most $e^{-c'|H_x|}$. As $v'$ varies the number of possible box assignments is at most
\[
           (2M|H|+1)^{q_0}=\exp(O((\log R)^2)),
\]
since in each coordinate the translated endpoints cut the circle into at most $2M|H|+1$ pieces. We may take the union over these assignments. Deleting $o(R)$ positions cannot remove all the disagreements. For $g\in H_x\cap F$ both points are in $J_j$ after translation by Step 1. This proves \eqref{smallread}. In particular $z_0(gx')=z_0(gx)$ for $g\in P_0$ by the boundary estimate.

To define the second function, associate independent random choices to the possible values of $z_0$. For each such value and each $\ell>L$ choose one coordinate of $v_\ell$ uniformly, translate it by an independent uniform angle and take the indicator of $[0,1/2)$. Multiply this indicator by an independent fair binary variable. On $J_j$ sum the resulting values modulo two, using the choices corresponding to $z_0(x)$. An empty sum is zero. For $g\in H_x$ the values $z_0(gx)$ are distinct. Hence these comparisons are independent as $g$ varies, and a point satisfying \eqref{smallread} uses precisely the same choices there.
If in one block more than $\sigma q_\ell/2$ coordinates of a given competing vector are at distance greater than $\tau/2$ from the original ones, the probability of disagreement is at least $p_*=\sigma\tau/4$. Indeed a randomly translated semicircle separates two points with probability twice their circular distance. As soon as one indicator differs, multiplication by the independent binary variables gives different sums modulo two with probability $1/2$. These probabilities are unchanged by translating both vectors by $v_\ell(g)$.

If there are no parameters $L<\ell<u_R$, \eqref{bigread} is vacuous. Otherwise, to make the estimate uniform in the competing vector, we use a finite grid. Let $\ell_*$ be the largest parameter considered here and use in each coordinate of block $\ell$ a mesh of covering radius $\delta_\ell=\delta\ell/\ell_*$. Choose $\delta<\tau/4$ so that $4\sum_{\ell>L}\delta_\ell<p_*/2$. By geometric growth this choice is independent of $R$. The logarithm of the cardinality of the product grid is at most
\[
   \sum_{\ell>L} q_\ell\log(3/\delta_\ell)
   = O_{C,\delta,\eta}(\ell_*)=o(R),
\]
by convergence of $\sum_{m\ge0}(1+m)(1+\eta)^{-m}$. For any grid point the probability that a selected coordinate is within $\delta_\ell$ of an endpoint after translation, for at least one $\ell$, is at most $4\sum_\ell\delta_\ell<p_*/2$. Thus for each grid point violating the bound with $\tau/2$, except with probability $e^{-c_*|H_x|}$ at least $p_*|H_x|/4$ disagreements persist throughout its mesh neighborhood. Taking the union over the grid gives an exceptional probability $o(1)$. Every vector violating \eqref{bigread} is within the mesh of such a grid point. Again the $o(R)$ missing positions cannot remove all disagreements. This proves \eqref{bigread}. Together with the boundary estimate it gives
\[
             d_{\rm Ham}(z_\ell(gx),z_\ell(gx'))\le\sigma q_\ell
                        \quad(g\in P_\ell),
\]
where $d_{\rm Ham}$ counts unequal coordinates. We have proved these estimates for fixed $x$, uniformly in $x'$, and will integrate with respect to $x$.

\smallskip
\noindent\textit{Step 3. The partitions and the measures of their elements.}
For each $i$ and $\ell<u_R$ select each possible word of arc indices independently with probability $e^{-\eta\ell}$, making independent choices even for parameters using $v_0$. Denote by $E_{i,\ell}$ the set of points whose word is selected when $\ell\le L$, and whose word is within Hamming distance $\sigma q_\ell$ of a selected word when $\ell>L$. If the word at $gx$ itself is selected at a trial, then $gx'\in E_{i,\ell}$ for every $x'$ as in Step 2.

Let $\Lambda$ be the finite set of thresholds used below, including $e^{-(1-2\eta)K}$ and $e^{-(1-2\eta)\ell}$ for every parameter $\ell$, and let $\nu$ be the distribution of $\psi(t)=(\ind_{\{t<u\}})_{u\in\Lambda}$ for $t$ uniformly distributed on $[0,1]$. Take a finite partition $\xi$ of $X$ into continuity sets of diameter smaller than the minimum distance between distinct elements of $U$. Independently of the preceding choices, assign to each $C\in\xi$ and each $i$ an independent uniform variable on $[0,1]$ and let $T_i$ equal this variable on $C$. Write
\[
  \mathcal I=\{1,\ldots,k\}\times U,\qquad
  \Pi_T(x)=\big(\psi(T_i(gx))\big)_{(i,g)\in\mathcal I}.
\]
For fixed $x$ the variables $T_i(gx)$ are independent under this assignment. All comparisons at a given $(i,g)$ use the same variable. We claim that if $\xi$ is sufficiently fine, then with probability at least $1-\eta^3$,
\[
            \|(\Pi_T)_*\mu-\nu^{\otimes\mathcal I}\|_{\rm TV}\le e^{-R^2}.
\]
Indeed, for each pattern $w$ the mean of $Z_w=\mu\{x:\Pi_T(x)=w\}$ is $\nu^{\otimes\mathcal I}(\{w\})$. For $x,y\in X$ the two patterns are independent whenever the elements of $\xi$ visited by $gx$, $g\in U$, are disjoint from those visited by $hy$, $h\in U$. Hence by Fubini's theorem
\[
 \operatorname{Var}(Z_w)
 \le \sum_{g,h\in U}\sum_{C\in\xi}\mu(g^{-1}C)\mu(h^{-1}C)
 \le |U|^2\max_{C\in\xi}\mu(C).
\]
The number of patterns is fixed before $\xi$ is chosen. Since $\mu$ has no atoms, the last maximum can be made arbitrarily small. The claim follows by applying Chebyshev's inequality to each pattern and summing.

For each $\ell\ge\theta R$ use $\ind_{\{T_i<e^{-(1-\eta)\ell}\}}$ as the corresponding coordinate of $B_j$. For the single remaining coordinate at $i$ put
\[
 \ell_i(y)=\max\{\ell<u_R:y\in E_{i,\ell}\},\qquad
 B_{j,i}^{\,0}(y)=\ind_{\{T_i(y)<e^{-(1-2\eta)\ell_i(y)}\}},
\]
when the set in the maximum is nonempty. Otherwise set $B_{j,i}^{\,0}(y)=0$. Unused coordinates are zero. These functions have null boundaries almost surely. If $B_j(y)\ne0$, then $T_i(y)<e^{-(1-2\eta)K}$ for some $i$. Taking any fixed $g\in U$ and using invariance of $\mu$, we obtain from the total variation estimate
\[
          \mu\{B_j\ne0\}\le k e^{-(1-2\eta)K}+e^{-R^2}\le a_R .
\]

At a position $(i,g)$ with $\ell<u_R$ declare success if the word at $gx$ itself is selected and $T_i(gx)<e^{-(1-2\eta)\ell}$. For $\ell\ge\theta R$ use the corresponding binary coordinate. The probabilities at unused entries are exactly those of Step 1, since $e^{-\eta\ell}e^{-(1-2\eta)\ell}=e^{-(1-\eta)\ell}$. For fixed $x$ we compare these trials with those in Step 1 before imposing the total variation estimate. Reveal the selection of a word only when it is needed. On a repeated use of a word for the same $(i,\ell)$ take a fresh independent selection in the experiment of Step 1. The variables $T_i(gx)$ are used at distinct positions. Thus, given the characters and the grids, the successive conditional probabilities in this experiment are exactly those of Step 1. In particular its sets $P_b$ are independent of the characters and the grids. On the event of separation in all $P_b$, a first repetition is impossible. The two experiments therefore agree, and the estimates of Step 2 hold, except on a set of probability $o(1)$.

Suppose now that there is a success at $\ell<u_R$. Given the characters, the grids and the entries examined in the course of the trials, the unexamined selections retain their independent distributions. For any $\ell'$ with $\ell<\ell'<u_R$, the appropriate $P_b$ contains both $g$ and all the group elements examined at $\ell'$. By separation, no word already examined for the same $i$ at $\ell'$ belongs to the Hamming neighborhood of the word at $gx$. This neighborhood contains at most $e^{\eta\ell'/2}$ words, and only one for $\ell'\le L$. The conditional probability that $gx\in E_{i,\ell'}$ for some such $\ell'$ is consequently at most
\[
                 \sum_{\ell<\ell'<u_R}e^{-\eta\ell'/2}=o(1).
\]
We discard a success at $\ell<u_R$ if $\ell_i(gx)>\ell$. Since $W\le\gamma R$, the preceding uniform bound gives an expected loss of $o(R)$ on the event of separation. We also discard the successes with $u_R\le\ell<\theta R$ and those with $gx\in V$. In the experiment of Step 1 the expected sum for the former is at most $2\eta^3\gamma R$ by the choice of $u_R$. For the latter, the law of the successive trials is the same for every fixed $x$. Integrating first in $x$ for each possible sequence of trials, we obtain the bound $\mu(V)\E W\le\eta^3\gamma R$. By Markov's inequality, Lemma~\ref{prune} and Step 2, except on a set of probability at most $3\eta^2+o(1)$ in the product of Haar measure and the distribution of the choices, some tuple has retained sum at least $(1-3\eta)\gamma R$. The exceptional events in Step 2 are measurable, since we used only finitely many box assignments and grid points. Restricting the choices to those satisfying the total variation estimate, we find that the mean measure of the exceptional set of points is at most
\[
                      \frac{3\eta^2+o(1)}{1-\eta^3}<6\eta .
\]
We may thus fix all the choices, including the auxiliary trials, so that the assertion holds on a set of measure at least $1-6\eta$.

Fix such an $x\notin L_j$ and the corresponding index $n$. For $x'\in\Q_n(x)\setminus L_j$ the preceding binary values agree at the retained positions by the choice of $V$, and there are no later contributions there. Thus the current binary values agree. At a retained success with $\ell\ge\theta R$ this implies $T_i(gx')<e^{-(1-\eta)\ell}$. At a retained success with $\ell<u_R$ the current value at $gx$ is one, since we retained the success only when $\ell_i(gx)=\ell$. By Step 2 we have $\ell_i(gx')\ge\ell$, whence $T_i(gx')<e^{-(1-2\eta)\ell}$. Let $\mathcal S$ consist of the retained positions and write $\ell(i,g)$ for their parameters. Once $x$ is fixed, every $x'\in\Q_n(x)\setminus L_j$ satisfies the indicated restrictions at these same positions. By the total variation estimate,
\[
 \begin{aligned}
   \mu(\Q_n(x))
     &\le \mu(L_j)+e^{-R^2}
             +\prod_{(i,g)\in\mathcal S} e^{-(1-2\eta)\ell(i,g)}\\
     &\le 2e^{-R^2}+\exp\big(-(1-2\eta)(1-3\eta)\gamma R\big).
 \end{aligned}
\]
The product is taken over distinct positions $(i,g)$. In particular, we have imposed no independence assumption on the conditional measure on $\Q_n(x)$.
Taking the sums modulo two from Step 1 and adjoining $\ind_A$ and the two functions on the $J_j$ to the first partition gives fixed finite partitions for all stages. The upper limit of the preceding good sets has measure at least $1-6\eta$, and $\sum_j\mu(L_j)<\infty$. Since the entropy of the rotation is zero, Theorem~\ref{severggap} gives
\[
 \Delta_{\rm erg}\ge(1-6\eta)(1-2\eta)(1-3\eta)\gamma .
\]
Let $\eta\downarrow0$ and $\gamma\uparrow\kappa$. This proves the equality as a supremum over finite partitions of the same rotation.
\end{proof}

\begin{cor}\label{finiteindex}
Suppose $G$ has an infinite subgroup $D$ of finite index with $[D,D]$ finite. For every array satisfying $(\Pb)$,
\[
                         \Delta_{\rm erg}=\kappa .
\]
For the information supremum one ergodic action of entropy zero suffices.
\end{cor}
\begin{proof}
Put $N_0=[D,D]$, $A=D/N_0$ and $d=[G:D]$. Fix a transversal $s_1=e,\ldots,s_d$ for the cosets $s_lD$. Let $X$ be the compact rotation used above for $A$. Induce it to the space $\{1,\ldots,d\}\times X$ with the product of uniform and Haar probabilities. The formula is
\[
    g(l,x)=(l',\pi(h)x),\qquad gs_l=s_{l'}h,\quad h\in D,
\]
where $\pi:D\to A$ is the quotient. This is an action by uniqueness of the decomposition. It is ergodic since the identity fiber has ergodic stabilizer action and the fibers are permuted transitively. It has entropy zero. For partitions given on each fiber by finite grids the number of names, with starting fiber fixed, grows at most polynomially by counting circle endpoints. Approximation proves the assertion for all finite partitions.

Fix a starting fiber $l$ and apply Lemma~\ref{cluster} on $G$. For each set $F$ record the $d$ sets in $A$
\[
       F^{l,v}=\{\pi(h):gs_l=s_vh,\ g\in F\},\qquad 1\le v\le d .
\]
We use $(i,v)$ as the coordinate index. Each $F^{l,v}$ is \fn\ and has size $|F|/(d|N_0|)+o(|F|)$ along the sequence at any level. Indeed right translation by $s_l$ preserves the left \fn\ property. Left multiplication by $s_ws_v^{-1}$ compares the sections at $v,w$, while $s_vhs_v^{-1}$ gives the \fn\ property in $D$ of the section at $v$ before projection. Saturation by $N_0$ adds $o(|F|)$ points because this subgroup is finite. This proves both assertions.
The sum of the symmetric differences from the projected reference tuple is still $o(R)$. The number of distinct projected tuples is at least $\exp(\gamma R-o(R))$. In fact projection specifies the full saturated sections of total size $O(R)$, from which the original sections are obtained by deleting $o(R)$ points. Deleting also the projected reference positions to count distinct additions loses only a further factor $\exp(o(R))$. Thus any smaller positive rate can be used in Lemma~\ref{prune}.

The construction of the partitions for $A$ uses only the distinct additions of size $o(R)$, the reference set of cardinality comparable to $R$ with $o(R)$ deletions, and its \fn\ property. In particular this construction does not require nesting between the different coordinates. For the positions $(i,v)$ use $(1,1)$ for the two functions of Step 2. On the fiber $v$ let partition $i$ record the corresponding $(i,v)$ observation. Include the fiber index in the first partition. The fiber at a single known group element determines the initial fiber, since $G$ permutes the fibers. Hence the measure of the whole atom starting in $l$ is $1/d$ times the Haar measure of the projected atom. Repetitions of a projected position prescribe the same symbol.

Carry this out for each possible initial fiber $l$ on the same induced system, and take the join of the resulting partitions at each level. Information can only increase under refinement, while the entropy rates are still zero. On each initial fiber we now have the full estimate with respect to its Haar probability. Averaging over the $d$ fibers therefore leaves the same lower bound. Letting the rate approach $\kappa$ and the errors tend to zero proves the corollary by Theorem~\ref{severggap}.
\end{proof}

\section{Averages on finite subgroups}\label{spec}

In the proof of Theorem~\ref{main}(3) we shall use sets of the form $H\cup\{g\}$, where $H$ is a finite subgroup. For a given $H$-name, the elements $g$ at which a specified symbol has small conditional probability form a subset depending on the name. We therefore need an estimate valid for all sufficiently large subsets of a single set.
For a finite group $K$ of order $M$, let $P$ denote projection onto constants on $\ell^2(K)$ and let
\[
 P_\nu v(k)=\sum_g\nu(g)v(gk),\qquad P_T=P_{\mathrm{unif}(T)}.
\]
Here $\nu$ is a probability mass function. We use counting measure for norms of masses, $\check\nu(g)=\nu(g^{-1})$ and $(\mu*\nu)(g)=\sum_h\mu(h)\nu(h^{-1}g)$. Thus $P_\nu P_\mu=P_{\mu*\nu}$.

\begin{thm}\label{hered}
There are absolute constants $a_0,c_0>0$ with the following property. Let $K=\mathrm{SL}_2(\mathbb F_q)$, $q$ a power of two tending to infinity. Choose $S$ uniformly among the subsets of size $\lfloor M^{a_0}\rfloor$. With probability tending to one,
\[
          \|P_T-P\|\le |T|^{-c_0}
             \quad\text{for every }T\subseteq S,\quad |T|\ge(\log M)^{20}.
\]

\end{thm}

Sabatini \cite[Theorem~1.2]{Sab} considers expansion for a fixed number of random generators in a quasirandom group. Here the set $T$ may be chosen after $S$, and the exponent is expressed in terms of $|T|$ even when $\log|T|/\log M$ tends to zero. We first give the consequence of the product and flattening estimates of Breuillard, Green, Guralnick and Tao \cite{BGGT} that we shall need.

\begin{lem}\label{flatten}
For each $d>0$ there is $c_d>0$ such that, for all sufficiently large $q$, if $\lambda$ is a probability on $K$ and $\nu=(\lambda*\check\lambda)^{*n}$ gives every coset of every proper subgroup mass at most $M^{-d}$, then
\[
                      \|P_\lambda-P\|\le M^{-c_d/n}.
\]
\end{lem}
\begin{proof}
In characteristic two $K=\mathrm{PSL}_2(\mathbb F_q)$ is simple for $q\ge4$. By \cite[Propositions~3.2 and~3.3]{BGGT} there exists $\beta>0$ such that every nontrivial irreducible complex representation has dimension at least $M^\beta$. Also for each $d>0$ there is $d'>0$ such that every $M^{d'}$-approximate subgroup of size between $M^d$ and $M^{1-d}$ generates a proper subgroup. Here an approximate subgroup with parameter $L$ is a symmetric set containing the identity whose square is covered by at most $L$ left translates of the set. Decrease $\beta$ to be less than $1/3$. Every proper subgroup has index at least $M^\beta$, by the action on its cosets. In these applications the bounded cover in the cited statements can be taken to be $\mathrm{SL}_2(q)$ itself, since the simply connected group of type $A_1$ has trivial center over this field.

Put $\nu_i=\nu^{*2^i}$. The coset bound persists since a left or right translate of a coset is again a coset, possibly of a conjugate subgroup. We may decrease $d$ to be less than $\beta/4$. As long as $\|\nu_i\|_2^2>M^{-1+\beta/2}$, we have $\|\nu_i*\nu_i\|_2<M^{-\theta}\|\nu_i\|_2$ for a sufficiently small fixed $\theta>0$. Indeed otherwise \cite[Proposition~A.1]{BGGT} gives an $M^{C\theta}$-approximate subgroup $A$ with
\[
 |A|\le M^{C\theta}\|\nu_i\|_2^{-2},\qquad
 \nu_i(Ax)\ge M^{-C\theta}
\]
for some $x$, absorbing constants for large $M$. The density in probability normalization is $M\nu_i$ with squared norm $M\|\nu_i\|_2^2$. The bound on singletons implies $|A|\ge M^{d-C\theta}$. Apply the preceding product theorem with exponent $d/2$, choosing $C\theta$ smaller than both $d/2$ and the corresponding approximation exponent. Then $A$ generates a proper subgroup, contradicting the coset estimate.
Thus after boundedly many steps $\|\nu_i\|_2^2\le M^{-1+\beta/2}$. The positive operator $P_{\nu_i}=(P_\lambda^*P_\lambda)^{n2^i}$ has squared Hilbert--Schmidt norm $M\|\nu_i\|_2^2$. Its eigenspaces on the orthogonal complement of the constants are invariant under right translations and each nonzero one has dimension at least $M^\beta$. Consequently
\[
 M^\beta\|P_\lambda-P\|^{4n2^i}
   =M^\beta\|P_{\nu_i}-P\|^2
   \le \|P_{\nu_i}\|_{\rm HS}^2
   \le M^{\beta/2}.
\]
Since $i$ is bounded in terms of $d$, taking the $(4n2^i)$th root gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hered}]
Fix $u=10^{-4}$ and $a_0=10^{-6}$. Take $\lfloor M^{a_0}\rfloor$ independent uniform elements of $K$. With probability tending to one they are distinct. We first prove that every sufficiently large subset of the indices contains a further subset, of at least half its size, on which Lemma~\ref{flatten} can be applied. For each integer $m$ in the following range choose $n$ as indicated.
\[
          (\log M)^8\le m\le M^{a_0},
     \qquad n=\left\lfloor u\frac{\log M}{\log m}\right\rfloor .
\]
Thus $n\ge100$ and $n\ge(u/2)\log M/\log m$. A letter of a word denotes an index of one of the chosen elements. In counting its occurrences we include both signs. We exclude the following possibilities on a set of $m$ indices.
\begin{enumerate}
\item A word of length at most $4n$ with a letter occurring just once has trace in the union of the proper subfields of $\mathbb F_q$.
\item Three words $w_1,w_2,w_3$ of length $2n$ each satisfy $w_1w_2^{-1}\ne e$, and the matrices $w_1w_2^{-1},w_3w_2^{-1}$ fix a common projective point over the algebraic closure. Some letter occurs exactly once in $w_3$ and does not occur in $w_1,w_2$.
\end{enumerate}

Here the words are evaluated in $K$. In either case distinguish one of the indicated letters occurring just once. With all other elements fixed, the conditional probability of the specified event is at most $M^{-1/8}$ for large $q$. Indeed, in (1) the product is uniform. For a given trace there are at most $2q^2$ matrices, as is seen by choosing the first diagonal entry and solving the determinant equation for the off-diagonal entries. The proper subfields together contain at most $(\log_2 q)\sqrt q$ elements. In (2) the first nonidentity quotient has at most two eigenlines since the center is trivial. Each of these has orbit of cardinality at least $q+1$. For a rational line this is immediate. For a nonrational eigenline over the quadratic extension, its stabilizer embeds by its eigenvalue in the norm-one group of order $q+1$. The second quotient is conditionally uniform. Since $M=q(q^2-1)$ these bounds give the assertion.

Delete the distinguished index of an occurrence of (1) or (2) and repeat as long as possible. For any prescribed sequence of $h=\lceil m/2\rceil$ such deletions the probability that all the indicated configurations occur is at most $M^{-h/8}$. In fact the first deleted index occurs in no later configuration. Integrate over its value first and then repeat this argument in the order of deletion. At each stage there are at most $(2m)^{6n+4}\le M^{1/100}$ choices of the words and the distinguished occurrence for large $M$. Since there are at most $M^{a_0m}$ choices for the initial set, the probability that any set allows $h$ deletions is at most
\[
 \sum_m M^{a_0m+(1/100-1/8)\lceil m/2\rceil}=o(1)
\]
where the sum extends over the indicated range of $m$. This remains true conditionally on distinctness. We have summed over prescribed configurations before making any choice of how to delete them.

Fix a realization for which the preceding conclusion holds. In every set of $m$ indices there is a subset $B$ of cardinality $s\ge m/2$ with neither configuration. Identify $B$ with the corresponding elements of $K$, let $\lambda$ be uniform on $B$ and let $\nu=(\lambda*\check\lambda)^{*n}$. Thus $\nu$ is the distribution of a product of $2n$ independent choices with alternating signs. Given any set of at most $4n$ indices, the probability that the product word contains no letter occurring just once outside this set is at most
\[
           (6n)^{2n}s^{-n}\le M^{-u/8}.
\]
Indeed there can be at most $n$ distinct new indices. Code each position by an old index or a class of new indices and then assign the new ones in at most $s^n$ ways. For the inequality use $\log(6n)\le (1/7)\log m$ eventually, $s\ge m/2$ and the lower bound on $n$.

We verify the hypothesis of Lemma~\ref{flatten} for every proper subgroup. Dickson's classification \cite[Theorem~A.1]{GZ} gives the isomorphism types. A dihedral subgroup is covered by at most two cosets of a cyclic group, which fixes an eigenline. A subgroup of upper triangular type has a normal elementary abelian $2$-subgroup with cyclic quotient. If this normal subgroup is trivial, the group is cyclic. Otherwise each nonidentity involution has just one eigenline in characteristic two. The commuting involutions preserve it, and by normality so does the entire subgroup. Exceptional subgroups have order at most $60$.
The remaining type is isomorphic to $\mathrm{PSL}_2(r)$ or $\mathrm{PGL}_2(r)$ for a proper subfield $\mathbb F_r$. Both groups are isomorphic to $\mathrm{SL}_2(r)$ here. Every element has order $1$, $2$, or dividing $r-1$ or $r+1$, by its eigenvalues in the defining representation over $\mathbb F_r$. This order restriction holds in every embedding. For an element of odd order in the ambient representation the eigenvalues are $z,z^{-1}$ with $z^r=z$ or $z^r=z^{-1}$. Hence its trace belongs to $\mathbb F_r$. Involutions have trace zero.

For a right coset of a subgroup of subfield type take a product word $w_2$ in it, if one exists. Every product word $w$ in this coset satisfies $\operatorname{tr}(ww_2^{-1})\in\mathbb F_r$. By the exclusion of (1) the preceding counting estimate applies with the indices of $w_2$ fixed. The argument also applies to a singleton since the identity has trace zero and $q$ is sufficiently large. For a coset of a point stabilizer containing distinct values $w_1,w_2$, every further word $w_3$ satisfies the common fixed point condition in (2). Apply the counting estimate with the indices of $w_1,w_2$ fixed. Taking at most $60$ such sets and using conjugates for left cosets proves the hypothesis with $d=u/16$. By Lemma~\ref{flatten} and $n\le u\log M/\log m$,
\[
                       \|P_B-P\|\le m^{-c_d/u}.
\]

Finally suppose that $t=|T|\ge(\log M)^{20}$ and $\|P_T-P\|>t^{-c_0}$. There exist real unit vectors $v,w$ orthogonal to constants for which
\[
        \frac1t\sum_{g\in T}\langle P_{\{g\}}v,w\rangle>t^{-c_0}.
\]
Each summand is at most one, so at least $t^{1-c_0}/2$ of them exceed $t^{-c_0}/2$. Take $m=\lfloor\sqrt t\rfloor$ of these elements and choose $B$ as above. Their average on $B$ still exceeds $t^{-c_0}/2$, contrary to the last norm estimate if $0<c_0<\min(1/4,c_d/(4u))$.
\end{proof}

\subsection{Averages depending on a finite partition}
Let $H_j$ be strictly increasing finite subgroups exhausting $G$, put $K_j=H_{j+1}$, $r_j=|H_j|$ and $M_j=|K_j|$. Suppose
\[
 \log M_j=O(r_j^3),\quad S_j\subseteq K_j\setminus H_j,\quad
 \liminf_j r_j^{-1}\log|S_j|>a\quad (a>0).
\]
Assume for each $0<\xi<a$ that there exists $c=c(\xi)>0$ such that eventually
\begin{equation}\label{spread}
       \|P_T-P\|\le e^{-c r_j}
       \quad\text{for every }T\subseteq S_j,\quad |T|\ge e^{\xi r_j}.
\end{equation}

\begin{prop}\label{adaptavg}
Under the above assumptions, let $Y$ be a finite-valued measurable function on an ergodic probability preserving $G$-system. Fix $0<\xi<a$. For each sufficiently large $j$ associate to each $H_j$-name $w$ a subset $T_j(w)$ of $S_j$ of cardinality at least $e^{\xi r_j}$. Then for every $f\in L^\infty(\mu)$,
\[
    \frac{1}{|T_j(Y_{H_j}(x))|}
       \sum_{g\in T_j(Y_{H_j}(x))} f(gx)
                       \longrightarrow \int f\,d\mu .
\]
The convergence holds almost everywhere, with an exceptional set which may depend on $Y$, $f$ and the given assignments.
\end{prop}
\begin{proof}
Consider the factor generated by $Y$ and take its product with a fair binary Bernoulli shift. This product is free and ergodic by freeness and mixing of the shift. Its entropy is $h(Y)+\log2$, by independence and the generating coordinate partition. Its Rokhlin entropy is at least this number. Indeed the entropy of any countable generating partition bounds the ordinary entropy from above, by approximating finite partitions by finite joins of its translates and using the \fn\ property. By Seward's factor theorem \cite[Theorem~1.1]{Sew} the product has a Bernoulli factor with a finite base of entropy $h(Y)+\log2$. A finite probability vector of this entropy exists by continuity. Pull back the factor to the product of the original action and the fair shift, and let $Z$ denote its coordinate at $e$. We use the same letters $\mu$ and $f$ on the extension. The variables $Z(gx)$ are independent and identically distributed. They need not be independent of $Y$ or $f$.

The joint process $(Y,Z)$ is a factor of the first product and has $Z$ as a factor. Thus $h(Y,Z)=h(Z)$. The averages on $H_j$ are conditional expectations on the decreasing invariant algebras of $H_j$ and hence converge by the reverse martingale theorem. Also $(\Ds)$ holds since the groups increase strictly. Applying Proposition~\ref{representative} to $(Y,Z)$ and to $Z$ and subtracting, we obtain
\[
       -r_j^{-1}\log\mu(Y_{H_j}(x)\mid Z_{H_j}(x))\longrightarrow0
                         \quad\text{almost surely}.
\]
For each name $u$ of $Z$ on $H_j$ list the names of $Y$ having conditional probability at least $e^{-\delta r_j}$ given $Z_{H_j}=u$. There are at most $m_j=\lceil e^{\delta r_j}\rceil$ such names. Complete the list to length $m_j$ with an arbitrary name, using an arbitrary list for null events, and write $w_l(u)$ for its $l$th member. For each fixed $\delta>0$ the actual $Y$-name belongs to this list eventually almost everywhere.

Fix $j$, abbreviating $r=r_j$, $K=K_j$, $M=M_j$ and $H=H_j$. Fix $1\le l\le m_j$. For $k\in K$ let $T(k,x)=T_j(w_l(Z_H(kx)))$ and define a matrix $D_l(x)$ on $\ell^2(K)$ by
\[
    (D_l(x)v)(k)=\sum_{h\in K}d_k(h)v(h),\qquad
    d_k(h)=\frac{\ind_{T(k,x)k}(h)}{|T(k,x)|}-\frac1M .
\]
Thus $d_k$ is the $k$th row of $P_{T(k,x)}-P$ and $\|d_k\|_2^2=1/|T(k,x)|-1/M\le e^{-\xi r}$. For every $k$ the name $Z_H(kx)$ has the distribution of $Z_H(x)$. Since $D_l^*D_l$ is the sum of the outer products of the individual rows, linearity of expectation gives
\[
   \E(D_l^*D_l)
   =\E_u\big[(P_{T_j(w_l(u))}-P)^*(P_{T_j(w_l(u))}-P)\big]
   \ \le\ e^{-2cr}\,\mathrm{Id}
\]
by \eqref{spread}, with $u$ distributed as $Z_H$. For this equality we have used only the common distribution of the names.
For each right coset $C=Hk$ put
\[
         A_C=\sum_{h\in C}d_h^*d_h .
\]
All the rows in this sum depend only on the $Z$-coordinates in $C$, since $Hh=C$ for $h\in C$. Thus the matrices $A_C$ are independent for distinct cosets. They are positive semidefinite and
\[
      D_l^*D_l=\sum_C A_C,\qquad
      \|A_C\|\le\operatorname{tr} A_C\le r e^{-\xi r}.
\]
By the matrix Chernoff inequality \cite[Corollary~5.2 and Remark~5.3]{Tr}, for $0<b<\min(2c,\xi)$ and large $j$,
\[
  \Prob\{\|D_l\|^2\ge e^{-br}\}
    \le M\left(\frac{e\,e^{-2cr}}{e^{-br}}\right)^{
                    e^{-br}/(r e^{-\xi r})}
    \le M\exp(-\exp((\xi-b)r/2)).
\]
Indeed, for a sum of independent positive semidefinite matrices of dimension $M$ with each norm at most $L$ and the norm of the mean of the sum at most $m$, the upper tail at $s\ge em$ is bounded by $M(em/s)^{s/L}$. Here $s=e^{-br}$, $m=e^{-2cr}$ and $L=r e^{-\xi r}$.

For $0<\delta<b$, the exceptional probability summed over $l$ is bounded by
\[
             m_jM\exp\big(-\exp((\xi-b)r/2)\big).
\] Outside this set the operator bounds hold simultaneously, and we may apply them to $v_x(k)=f(kx)$ even though $v_x$ may depend on all the rows. Hence
\[
     \frac1M\sum_{k\in K}\max_{l\le m_j}|(D_l(x)v_x)(k)|^2
                 \le m_j e^{-br}\|f\|_\infty^2 .
\]
On the exceptional set the left hand side is at most $4\|f\|_\infty^2$. Since $(D_l(x)v_x)(k)=(D_l(kx)v_{kx})(e)$, integration and invariance give
\[
 \int\max_{l\le m_j}|(D_l(x)v_x)(e)|^2\,d\mu(x)
 \le m_j\|f\|_\infty^2
 \big(e^{-br}+4M\exp(-\exp((\xi-b)r/2))\big).
\]
The right hand side is summable in $j$ since $\delta<b$, $\log M_j=O(r_j^3)$ and $r_{j+1}\ge2r_j$. Hence the maximum at $e$ tends to zero almost everywhere. The actual $Y$-name eventually belongs to the list, so the average in the proposition differs from $\Av_{K_j}f(x)$ by a quantity tending to zero. The latter averages converge to $\int f\,d\mu$ by the reverse martingale theorem and ergodicity. The assertion involves only the original system and therefore holds there.
\end{proof}

\begin{cor}\label{oneextra}
Assume \eqref{spread} and the size conditions preceding it. Let $Y$ and $V$ be finite-valued measurable functions on an ergodic system. If each $C_j$ is a finite-valued function of $Y_{H_j}$, then almost everywhere
\[
     \max_{g\in S_j}\frac{-\log\mu(V(gx)\mid C_j(x))}{r_j}\longrightarrow0 .
\]
Here the conditional probability is evaluated at the observed value of $V(gx)$. In particular, the sequence consisting at stage $j$ of $H_j$ and all sets $H_j\cup\{g\}$, $g\in S_j$, satisfies both full ordinary formulas of Theorem~\ref{equiv}.
\end{cor}
\begin{proof}
Fix a symbol $v$ of positive probability $p$, $\epsilon>0$, and $0<\xi<\min(a,\epsilon)$. For a value $z$ of $C_j$ put
\[
       E_j(z)=\{g\in S_j:\mu(V(gx)=v\mid C_j=z)<e^{-\epsilon r_j}\}.
\]
Values $z$ of probability zero may be omitted. Put $T_j=E_j(z)$ when $|E_j(z)|\ge e^{\xi r_j}$ and $T_j=S_j$ otherwise. Since $z$ is determined by the $H_j$-name, Proposition~\ref{adaptavg} gives convergence of the average of $\ind_{\{V=v\}}$ over $T_j$ to $p>0$. On the other hand, denoting the event $|E_j(C_j)|\ge e^{\xi r_j}$ by $D_j$, conditioning on $C_j$ gives
\[
      \int_{D_j}\Av_{T_j}\ind_{\{V=v\}}\,d\mu\le e^{-\epsilon r_j}.
\]
These integrals are summable. Therefore almost every point belongs to only finitely many $D_j$. On $D_j^c$ the conditional probability that $v$ occurs at some position of $E_j(C_j)$ is at most $e^{-(\epsilon-\xi)r_j}$. By the Borel--Cantelli lemma, taking all symbols of positive probability and a countable sequence $\epsilon\downarrow0$ gives the first assertion. For the second take $V=Y$, $C_j=Y_{H_j}$, and apply the chain rule, the ordinary information formula on $H_j$ and Theorem~\ref{equiv}.
\end{proof}

\section{Proof of Theorem~\ref{main}(3)}\label{tri}

We construct two disjoint subsets $S_j$ and $B_j$ of $H_{j+1}\setminus H_j$. The preceding corollary will apply to every element of $S_j$. For $B_j$ we use different cosets of an infinite subgroup to obtain the reverse inequality from a binary partition.

\begin{proof}
Let $k=1$, $t_n=|F_n|$ and
\[
     G=\mathrm{SL}_2(\overline{\mathbb F}_2),\quad
     H_j=\mathrm{SL}_2(\mathbb F_{2^{m_j}}),\quad r_j=|H_j|.
\]
Take $m_1\ge2$ and let $m_{j+1}$ be the least multiple of $(j+1)m_j$ greater than or equal to $j^2r_j/(3\log2)$. Then every positive integer eventually divides $m_j$, so the $H_j$ increase strictly to $G$. Since the rounding error is at most $(j+1)m_j$, $M_j=r_{j+1}$ satisfies $\log M_j\sim j^2r_j$. Thus $G$ is countably infinite, locally finite and amenable. It is simple, since any nonidentity element in a normal subgroup normally generates each sufficiently large $H_j$.
Write $\mathbb F_{2^{m_{j+1}}}=\mathbb F_{2^{m_j}}\oplus V_j$ over $\mathbb F_2$, and $u(v)=\left(\begin{smallmatrix}1&v\\0&1\end{smallmatrix}\right)$. Put
\[
       L_0=G,\qquad L_j=\left\{u(v):v\in\bigoplus_{i>j}V_i\right\}
       \quad (j\ge1).
\]
These subgroups decrease, and $L_j$ is infinite and of infinite index for $j\ge1$. Let $\lambda_j$ be a sequence of positive rationals with $1/j\le\lambda_j\le j$ in which each positive rational occurs infinitely often. For example, concatenate the lists of $p/q$ with $1\le p,q\le l$ for $l=1,2,\ldots$. For all sufficiently large $j$ choose disjoint sets $B_j,S_j\subset H_{j+1}\setminus H_j$ such that
\[
 \begin{split}
     &B_j\subset\{u(v):0\ne v\in V_j\},\qquad
                  |B_j|=\lfloor\exp(\lambda_j r_j)\rfloor,\\
     &|S_j|=\lfloor\exp(jr_j)\rfloor,\qquad S_j\ \text{satisfies \eqref{spread} for each fixed }\xi>0 .
 \end{split}
\]
Indeed $\log|V_j|\sim j^2r_j/3$. Choose $B_j$ first. Apply Theorem~\ref{hered} to $H_{j+1}$, remove the elements of $B_j$ and $H_j$, and choose $S_j$ from the remaining set. This is possible since $a_0\log M_j-jr_j\to\infty$. As $\log\log M_j=o(r_j)$, \eqref{spread} holds with $c=c_0\xi$ for each fixed $\xi>0$. Fix an order on each of $B_j$ and $S_j$. These choices are independent of $a$ and $b$.

For $0\le b\le a\le\infty$, take $H_j$ followed by $N_j(a)=\lfloor\exp(\min(a,j)r_j)\rfloor$ sets $H_j\cup\{g\}$ at stage $j$. If $\lambda_j\le b$, use all the elements of $B_j$ first and then as many elements of $S_j$ as are needed. Otherwise use $S_j$ alone. When $\lambda_j\le b$ we have $|B_j|\le N_j(a)$. In the common finite initial segment take only the subgroups. Denote the resulting sequence by $\{F_n^{a,b}\}$, writing $F_n$ when the parameters are fixed. Each sequence is left \fn\ and satisfies $(\Pb)$, since adding one element changes a bounded average by at most $2\|f\|_\infty/(r_j+1)$ and the subgroup averages converge by the reverse martingale theorem. The only cardinalities are $r_j$ and $r_j+1$, whence $\kappa=a$. For fixed $a$ the ordered sets of extra elements for two choices of $b$ have equal lengths. Match them in order and extend each matching to a permutation of $H_{j+1}\setminus H_j$. Together with the identity on the first subgroup these permutations give the required bijection of $G$. If $a>0$, at the last set of stage $j$ the union of the preceding inverse sets multiplied by this set has at least $N_j(a)-1$ elements. The sequence is therefore not tempered.

Let $Y$ be any finite observation on an ergodic system. By Corollary~\ref{oneextra}, the conditional information of $Y(gx)$ given $Y_{H_j}$ is $o(r_j)$ uniformly over $g\in S_j$. For $B_j$ we have, for every $\epsilon>0$,
\[
 \mu\left\{\max_{g\in B_j}-\log\mu(Y(gx)\mid Y_{H_j}(x))
                             >(\lambda_j+\epsilon)r_j\right\}
 \le|\operatorname{range}(Y)|e^{-\epsilon r_j}.
\]
Indeed, given a fixed $H_j$-name we sum the conditional probabilities first over the possible symbols and then over the $|B_j|$ elements. For this fixed $Y$ take the intersection of the sets of full measure given by Corollary~\ref{oneextra}, the ordinary information formula on $H_j$ and the Borel--Cantelli lemma applied to the last estimate for $\epsilon=1/l$, $l\ge1$. On this set the chain rule gives
\[
      \limsup_n |F_n|^{-1}\Info(Y_{F_n})\le h(Y)+b
\]
simultaneously for $0\le b\le a\le\infty$. Indeed the estimate on $S_j$ holds for all its elements and the elements of $B_j$ are used only if $\lambda_j\le b$. Thus $\Delta_{\rm erg}\le b$ by Theorem~\ref{severggap}.

We next construct a single ergodic measure giving the reverse inequality. For each sufficiently large $j$ and each right coset $L_jg$ take mutually independent binary variables $Z_{j,L_jg}$ with probability of one given by
\[
               p_j=\exp(-\lambda_j r_j+\sqrt{r_j}).
\]
Start sufficiently late that $p_j<1/2$. On this product space let $(hx)_{j,L_jg}=x_{j,L_jgh}$ and put $Y(x)=\bigoplus_j Z_{j,L_j}(x)$, where the sum is taken modulo two. Since $\sum_j p_j<\infty$ it is finite almost surely at every translate. Moreover,
\[
     (1+|B_j|)\sum_{l>j}p_l\le e^{-r_j^2}.
\]
Indeed $p_l\le e^{-r_l/(2l)}$, $r_{l+1}\ge\exp(l^2r_l/2)$ eventually, and the sum is bounded by $2e^{-r_{j+1}/(2j+2)}$.

To prove ergodicity, consider two events depending on finitely many coordinates. For a fixed pair of cosets at the same level the translations causing the two coordinates to coincide form a coset of a conjugate of $L_j$. Its density along any left \fn\ sequence tends to zero, since it has arbitrarily many disjoint left translates whose proportions differ by $o(1)$. A translation avoiding all the finitely many coincidences therefore makes the two events independent. Approximating an invariant event by a finite coordinate event and translating this approximant to be independent of itself shows that the invariant event has measure zero or one.
For fixed $j$ the number of right cosets $L_jg$ meeting $F$ is $o(|F|)$ along any \fn\ sequence. In fact choose $m$ distinct elements of $L_j$. For all but $o(|F|)$ points $g\in F$ the $m$ translates of $g$ by these elements belong to $F$. Each coset containing such a $g$ thus contains at least $m$ points of $F$. Divide by $|F|$ and let $m$ increase. The same argument applies to $hF$ for fixed $h$, which is again \fn. Every finite coordinate partition consequently has entropy zero. Approximation in entropy proves the assertion for the action and hence for the binary process.

For $g\in B_j$ we have $g\in L_{j-1}$. Thus all coordinates before stage $j$ agree at $e$ and $g$. At stage $j$ the $1+|B_j|$ right cosets corresponding to $\{e\}\cup B_j$ are distinct. Condition on all variables except $Z_{j,L_jg}$, $g\in B_j$. Then $Y(x)$ is fixed, and for each $g$ the equality $Y(gx)=Y(x)$ prescribes one of the two values of $Z_{j,L_jg}$. By independence and $p_j<1/2$, the conditional probability of agreement at all these positions is at most
\[
 (1-p_j)^{|B_j|}\le\exp(-e^{\sqrt{r_j}}/2).
\]
This bound and the bound in the preceding tail estimate are summable. Hence almost surely at every sufficiently large $j$ there exists $g\in B_j$ for which $Y(x)\ne Y(gx)$. For a fixed $g\in B_j$, on the other hand, disagreement requires a nonzero variable at $e$ or $g$ at some stage $l\ge j$. Its probability is at most $2p_j+e^{-r_j^2}$. Denote the law of the binary process by $\mu$, and now write $x$ for a point of the full shift. For almost every $x$ choose $g\in B_j$ with $x_e\ne x_g$ at each sufficiently large stage. Since $e\in H_j$, we have $[x]_{H_j\cup\{g\}}\subset\{y:y_e\ne y_g\}$. The preceding estimate for this fixed $g$ gives
\[
 \frac{-\log\mu([x]_{H_j\cup\{g\}})}{r_j+1}
        \ge\frac{-\log(2p_j+e^{-r_j^2})}{r_j+1}
        \ge\lambda_j-o(1),
\]
uniformly in $g$, since $\lambda_j\le j$. For every $b>0$,
\[
              \limsup_{j:\ \lambda_j\le b} \lambda_j=b
\]
including $b=\infty$. Together with the upper bound this gives the exact upper information rate $b$ for the generating coordinate partition. When $b=0$ use nonnegativity. Thus $\Delta_{\rm erg}=b$ by Theorem~\ref{severggap}.

Finally put
\[
        Z=\{x:-r_j^{-1}\log\mu([x]_{H_j})\longrightarrow0\}
            \subseteq \{0,1\}^G .
\]
This Borel set has full measure by the information formula on $H_j$. Given $\epsilon>0$, take a finite window $E\ni e$ sufficient for $\epsilon$-closeness. Eventually $EH_j=H_j$. For $\delta>0$ cover $Z$ by the increasing sets on which $\mu([x]_{H_j})\ge e^{-\delta r_j}$ for every $j$ after a fixed index. On each set at most $e^{\delta r_j}$ different $H_j$-names occur. For each such name a packing at stage $j$ has at most $2^{|E|}$ members. Indeed, each ball contains a cylinder prescribing at most $|E|$ further symbols, and these cylinders are disjoint in the full shift. Under the fair product measure outside $H_j$ each has mass at least $2^{-|E|}$. Summing over $j$ at any exponent greater than $\delta$ and then letting $\delta\downarrow0$, we get $h^{P}_{\rm top}(Z)=0$.
The coordinate partition gives the lower estimate for $\overline h_\mu(x)$. Apply the upper estimate already proved to the finite partitions corresponding to a countable exhaustion of $G$ by windows. Each has entropy zero and agreement on its name implies the required Bowen ball condition. It follows that $\overline h_\mu(x)=b$, and the subsequence of subgroups gives $\underline h_\mu(x)=0$. We take the countable intersection of the sets of full measure for these windows, the positive rational errors and the inequalities at $\{e\}\cup B_j$. All estimates were made on the whole of $S_j$ and $B_j$ before choosing the parameters. Thus the same intersection works for every $0\le b\le a\le\infty$.
\end{proof}

We remark that this group is neither residually finite nor maximally almost periodic. Indeed, by the dimension estimate in Lemma~\ref{flatten} every fixed finite-dimensional unitary representation is trivial on $H_j$ for all sufficiently large $j$. The assertion follows from the Peter--Weyl theorem, since finite-dimensional unitary representations separate points of a compact group.

\section{Weighted Bowen pressure}\label{bow}

The lower local entropy gives a lower bound for Bowen pressure. For the reverse inequality we shall use a common sequence of convex combinations of the averages on $F_{i,n}$, $1\le i\le k$.

With $\Phi_n$ and $B_n$ as in Section~\ref{sevgap}, let $M^s_{N,r}(X_1)$ be the infimum of
\[
       \sum_j\exp(-s t_{n_j}+\sup_{A_j}\Phi_{n_j})
\]
over countable covers by nonempty Borel sets $A_j\subseteq B_{n_j}(x_j,r)$, $n_j\ge N$. Let $P^B(f,r)$ be the infimum of $s$ for which the limit in $N$ is zero, and $P^B(f)$ its limit as $r\downarrow0$. Write
\[
       V_c(f)=\sup_{\mu\in M(X_1,G)}
                   \left(h_c(\mu)+\int f\,d\mu\right),
\]
where $h_c(\mu)=\sum_{i:c_i>0} c_i h_{(\tau_i)_*\mu}(X_i,G)$. The supremum may be taken over $\mu\in E(X_1,G)$ by affinity of entropy under ergodic decomposition. Indeed, for a finite partition, conditioning on a finite partition into invariant sets changes block entropy by at most the entropy of the latter partition. Hence the rate is unchanged. By the infimum formula of Lemma~\ref{basic} we may first bound this rate by the conditional entropy per site on any fixed $K$ and then increase the invariant partitions to generate the invariant algebra. Taking the infimum over $K$ proves equality with the rate conditional on that algebra. Along a \fn\ sequence this last rate is the integral of the component rates by bounded convergence. Increasing generating partitions on the factors and monotone convergence give the assertion for $h_c$.
For $F\in\mathcal F(G)$ denote by $m_F$ the uniform probability on $F$. We say that the family $\{F_{i,n}\}$ is \emph{balanced} if for every $N$ and every $\epsilon>0$ there is a finitely supported probability vector $(p_n)_{n\ge N}$ such that
\[
          \max_i\Big\|\sum_n p_n(m_{F_{i,n}}-m_{F_{1,n}})\Big\|_1<\epsilon.
\]
The same coefficients $p_n$ are used for all $i$.
\begin{thm}\label{covering}
The equality $P^B(f)=V_c(f)$ holds for every compact metric tower and every continuous $f$ if and only if the array satisfies $(\Pb)$ and is balanced. It suffices to test equality for zero potential on finite alphabet subshifts with one-block factor maps. The universal lower bound $P^B(f)\ge V_c(f)$ alone is equivalent to $(\Pb)$. In particular no balance condition is needed for a single sequence.
\end{thm}

Suppose first that $(\Pb)$ holds. Let $\mu\in E(X_1,G)$ and $s<h_c(\mu)+\int f\,d\mu$. By Theorem~\ref{equiv} and convergence of the averages of $f$, we can choose $r>0$, a Borel set $Z$ of positive measure and $N$ such that
\[
      \mu(B_n(x,2r))\le\exp(-st_n+\Phi_n(x))
                            \qquad(x\in Z,\ n\ge N).
\]
Each covering set meeting $Z$ is contained in such a ball about any point of the intersection. Summing over a cover gives $M^s_{N,r}(X_1)\ge\mu(Z)$, proving $P^B(f)\ge V_c(f)$.

For the upper bound we may restrict the sequence to the representatives in \eqref{near}. In fact restriction can only increase the covering pressure. Conversely, given $r>0$, take finite partitions of diameter less than $r$ on all factors. Subdivide a covering set for index $n$ according to the elements of these partitions at the positions of the representative missing from the given tuple. There are $\exp(o(t_n))$ parts. Each part has diameter at most $2r$ in the representative metric and the corresponding supremum of the potential increases by at most $o(t_n)$. Since $t_{r(n)}/t_n\to1$, increasing the exponent by any fixed positive number absorbs this factor on a sufficiently late tail. The indices $r(n)$ tend uniformly to infinity on tails, so we obtain equality of the pressures by letting the radii tend to zero. Moreover, the uniform probabilities on corresponding sets differ by $o(1)$ in $\ell^1$. Summing the coefficients at the representatives thus preserves balance, and the converse follows by using the same coefficients on the original sequence. Accordingly, in Lemma~\ref{frost} and Propositions~\ref{upper} and~\ref{unbalanced} we assume
\[
          \sum_{n=1}^\infty e^{-\delta t_n}<\infty
                       \qquad\text{for every }\delta>0 .
\]

\begin{lem}\label{frost}
For every real $s<P^B(f)$ there are $r>0$, $N$ and a Borel probability $\nu$ on $X_1$ such that
\[
 \nu(B_n(x,r))\le\exp(-st_n+\Phi_n(x))
 \qquad(x\in X_1,\ n\ge N).
\]
\end{lem}
\begin{proof}
For a bounded real function $v$ on $X_1$ and $q\in\R$, define
\[
 W^q_{N,r}(v)=\inf\sum_j a_j\exp(-qt_{n_j}+\sup_{A_j}\Phi_{n_j}),
\]
where $a_j>0$, $n_j\ge N$ and $A_j$ are nonempty Borel subsets of $B_{n_j}(x_j,r)$ such that $\sum_j a_j\ind_{A_j}\ge v$. As in the definition of $M^q_{N,r}$, the family is finite or countable. Here we also allow the empty family.
We first compare these weighted covers with the covers defining the pressure. Given $\delta>0$, for all sufficiently large $N$ we have
\[
 M^{q+\delta}_{N,3r}(X_1)\le W^q_{N,r}(\ind_{X_1})\le M^q_{N,r}(X_1).
\]
The second inequality follows by taking $a_j=1$. For the first, choose $N$ with $\sum_{n\ge N}e^{-\delta t_n/2}<1$. For any admissible weighted cover of $\ind_{X_1}$ the sets
\[
 Z_n=\left\{x:\sum_{j:n_j=n}a_j\ind_{A_j}(x)>e^{-\delta t_n/2}\right\}
\]
cover $X_1$. Put $Z_{n,l}=Z_n\cap\{l\le \Phi_n<l+1\}$ for $l\in\Z$. For each nonempty $Z_{n,l}$, choose a maximal $2r$-separated subset with respect to $\rho_n$. This subset is finite and the balls $B_n(x,3r)$ centered at its points cover $Z_{n,l}$. Moreover, each $A_j$ with $n_j=n$ contains at most one of these points. Since $x\in Z_{n,l}$, the weight of $B_n(x,3r)\cap Z_{n,l}$ at $q+\delta$ is bounded by
\[
 e^{1-\delta t_n/2}
 \sum_{\substack{j:n_j=n\\x\in A_j}}a_j\exp(-qt_n+\sup_{A_j}\Phi_n).
\]
Note that $\|\Phi_n\|_\infty=O(t_n)$. Hence at most $C(1+t_n)$ of the sets $Z_{n,l}$ are nonempty for each $n$. Summing over the chosen points and then over $l$ and $n$, and taking $N$ large enough that $C(1+t_n)e^{1-\delta t_n/2}\le1$ for $n\ge N$, we obtain the first inequality.

Choose $s<q<q+\delta<P^B(f)$ and $r>0$ such that $P^B(f,3r)>q+\delta$. By the uniform continuity of $f$ and the fact that $|F_{1,n}|/(c_1t_n)\to1$, we may take $r$ so small that
\[
 \sup_{B_n(x,r)}\Phi_n\le \Phi_n(x)+(q-s)t_n
\]
for all $x$ and all sufficiently large $n$. It follows from the comparison and compactness that $1\le a=W^q_{N,r}(\ind_{X_1})<\infty$ for $N$ sufficiently large. The functional $b\ind_{X_1}\mapsto b$ on constant functions is dominated by the sublinear functional $a^{-1}W^q_{N,r}$. By the Hahn--Banach theorem it extends to a linear functional on $C(X_1,\R)$ with the same bound. Since $W^q_{N,r}(v)=0$ for $v\le0$, the extension is positive. Let $\nu$ be the probability measure given by the Riesz representation theorem. Applying the bound to continuous functions $0\le v\le\ind_{B_n(x,r)}$ and using regularity, we get
\[
 \nu(B_n(x,r))\le a^{-1}\exp(-qt_n+\sup_{B_n(x,r)}\Phi_n).
\]
This implies the desired inequality.
\end{proof}

\begin{prop}\label{upper}
Under the above summability assumption, if the family is balanced, then $P^B(f)\le V_c(f)$ for every sequence of factor maps and every $f\in C(X_1,\R)$.
\end{prop}
\begin{proof}
Let $s<P^B(f)$ and choose $r,N$ and $\nu$ as in Lemma~\ref{frost}. For each $j$ take the coefficients $p_{j,n}$ in the definition of balance with $n\ge j$ and $\epsilon=1/j$. Put
\[
 \nu_{i,n}=\frac1{|F_{i,n}|}\sum_{g\in F_{i,n}}g\nu,\qquad
 \mu_j=\sum_n p_{j,n}\nu_{1,n}.
\]
Passing to a subsequence if necessary, we may assume that $\mu_j$ converges weakly to $\mu$. By the \fn\ property, $\mu$ is invariant. It follows from balance that $\sum_n p_{j,n}\nu_{i,n}$ converges to $\mu$ for every $i$. Multiplying the averages at levels $i$ and $i-1$ by $|F_{i,n}|/t_n$ and $|F_{i-1,n}|/t_n$, respectively, and taking their difference, we obtain
\[
 \sum_n\frac{p_{j,n}}{t_n}\sum_{g\in S_{i,n}}g\nu
 \ \longrightarrow\ c_i\mu
\]
in the weak topology, since $b_i-b_{i-1}=c_i$. For $i=1$ we take the second summand to be zero.

For each $1\le i\le k$, take a finite Borel partition $\xi_i$ of $X_i$ with $(\tau_i)_*\mu(\partial\xi_i)=0$ such that every atom and its images in $X_{i+1},\ldots,X_k$ have diameter less than $r$. Such partitions can be obtained from finite covers by balls with boundaries of measure zero, by the uniform continuity of the factor maps. Let $\alpha_i=\tau_i^{-1}\xi_i$. Since $g\in S_{i,n}$ occurs in $F_{l,n}$ precisely for $l\ge i$, the atom of $\bigvee_i\alpha_i^{S_{i,n}}$ containing $x$ is contained in $B_n(x,r)$. By Lemma~\ref{frost}, integrating the resulting estimate on the information of this partition and using subadditivity, for $n\ge N$ we have
\[
 s\le\sum_i\frac{H_\nu(\alpha_i^{S_{i,n}})}{t_n}
       +\frac{|F_{1,n}|}{c_1t_n}\int f\dd\nu_{1,n}.
\]
Fix a finite set $K\ni e$. We apply the inequality in the proof of Lemma~\ref{basic} to $H_\nu(\alpha_i^{S_{i,n}})$ and take the sum with coefficients $p_{j,n}$. Note that $|D_K(S_{i,n})|/t_n\to0$, also when $c_i=0$. For $c_i>0$, by concavity of entropy the contribution of the terms involving $\alpha_i^K$ is at most
\[
 \frac{a_{i,j}}{|K|}H_{\theta_{i,j}}(\alpha_i^K),\qquad
 a_{i,j}\theta_{i,j}=\sum_n\frac{p_{j,n}}{t_n}
                  \sum_{g\in S_{i,n}}g\nu ,
\]
where $\theta_{i,j}$ is a probability measure for large $j$. Then $a_{i,j}\to c_i$ and $\theta_{i,j}\to\mu$ weakly. Since $\mu$ is invariant, $\mu(\partial\alpha_i^K)=0$, and hence $H_{\theta_{i,j}}(\alpha_i^K)\to H_\mu(\alpha_i^K)$. For $c_i=0$ we use $H_\nu(\alpha_i^{S_{i,n}})\le |S_{i,n}|\log|\alpha_i|$. Letting $j\to\infty$, we obtain
\[
 s\le\sum_i\frac{c_i}{|K|}H_\mu(\alpha_i^K)+\int f\dd\mu .
\]
Taking $K$ along a \fn\ sequence with $e\in K$, we have
\[
 s\le\sum_{i:c_i>0}c_i h_{(\tau_i)_*\mu}(G,\xi_i)+\int f\,d\mu
 \le h_c(\mu)+\int f\,d\mu\le V_c(f).
\]
Letting $s$ increase to $P^B(f)$ proves the proposition.
\end{proof}

\begin{prop}\label{unbalanced}
Under the same summability assumption, if the family is not balanced, there is a sequence of full shifts and factor maps, depending only on $k$, for which $P^B(0)>V_c(0)$.
\end{prop}
\begin{proof}
Since balance fails, for some $N$ the closed convex hull of
\[
 \left\{(m_{F_{i,n}}-m_{F_{1,n}})_{i=2}^k:n\ge N\right\}
       \subseteq\ell^1(G)^{k-1}
\]
does not contain the origin. By the separation theorem there exist bounded real functions $v_i$ on $G$, $2\le i\le k$, and $\delta>0$ such that
\[
 \sum_{i=2}^k(\bar v_{i,F_{1,n}}-\bar v_{i,F_{i,n}})\ge\delta
       \quad(n\ge N),\qquad
 \bar v_{i,F}=|F|^{-1}\sum_{g\in F}v_i(g).
\]
To distinguish the two averages in this inequality, we use three symbols at the first level and distinguish only zero from nonzero at the subsequent levels. Let $X_1$ be the full shift on $\{0,1,2\}^{k-1}$ with coordinates $2,\ldots,k$. For $2\le l\le k$ let $X_l$ be the full shift on $\{0,1\}^{k-l+1}$ with coordinates $l,\ldots,k$. The map from $X_1$ to $X_2$ replaces each coordinate by its nonzero indicator and the map from $X_l$ to $X_{l+1}$ for $l\ge2$ omits coordinate $l$. These are onto one-block maps.
Put $H(p)=-p\log p-(1-p)\log(1-p)$. For an invariant probability measure on $X_1$, let $p_i$ denote the probability that coordinate $i$ at $e$ is nonzero. The entropy of this coordinate at $e$ is bounded by $H(p_i)+p_i\log2$ on $X_1$ and equals $H(p_i)$ on $X_l$ for $2\le l\le i$. Hence by subadditivity $h_c(\mu)\le\sum_{i=2}^kL_i(p_i)$, where
\[
 L_i(p)=b_i H(p)+b_1 p\log2 .
\]
Taking the product measure with probabilities $(1-p_i,p_i/2,p_i/2)$ independently at all sites and in all coordinates, we obtain equality. Thus $V_c(0)=\sum_{i=2}^k L_i(p_i^*)$, where $p_i^*\in(0,1)$ satisfies $b_iH'(p_i^*)=-b_1\log2$.

We now vary the probabilities with the group element. Set $p_{i,g}=p_i^*+\theta v_i(g)$ with $\theta>0$ so small that all these numbers lie in a fixed compact subinterval of $(0,1)$. Let $\nu$ be the product probability obtained by using $p_{i,g}$ at $g$. Denote by $C_n(x)$ the cylinder prescribing the symbols of $x$ on $F_{1,n}$ and the nonzero indicators of coordinate $i$ on $F_{i,n}\setminus F_{1,n}$ for $2\le i\le k$. Then
\[
 \int -\log\nu(C_n(x))\dd\nu(x)
 =\sum_{i=2}^k\left(\sum_{g\in F_{i,n}}H(p_{i,g})
                 +\log2\sum_{g\in F_{1,n}}p_{i,g}\right).
\]
Dividing by $t_n$ and applying Taylor's formula at $p_i^*$, we see that the constant term is $V_c(0)+o(1)$. By the choice of $p_i^*$, the linear term is
\[
 \theta b_1\log2\sum_{i=2}^k
       (\bar v_{i,F_{1,n}}-\bar v_{i,F_{i,n}})+o(1).
\]
The absolute value of the remainder is at most $C\theta^2$ for all sufficiently large $n$. It follows from the choice of the functions $v_i$ that we can fix $\theta>0$ and $a>0$ such that
\[
 \int -\log\nu(C_n(x))\,d\nu(x)\ge(V_c(0)+2a)t_n
\]
for all sufficiently large $n$.

Note that $-\log\nu(C_n(x))$ is a sum of $O(t_n)$ independent uniformly bounded random variables. For each centered summand $Y$ we have $\log\E e^{uY}\le Cu^2$ for $|u|\le1$, with $C$ independent of $n$. Taking a fixed negative $u$ sufficiently close to zero and applying the exponential Markov inequality, we obtain
\[
 \nu\{x:-\log\nu(C_n(x))<(V_c(0)+a)t_n\}\le e^{-\kappa_0 t_n}
\]
for some $\kappa_0>0$. By the summability assumption and the Borel--Cantelli lemma there exist a Borel set $K$ with $\nu(K)>0$ and $N_0\in\N$ such that $\nu(C_n(x))\le e^{-(V_c(0)+a)t_n}$ for all $x\in K$ and $n\ge N_0$.
Take $r>0$ so small that any two points in the same $r$-ball in $X_i$ have the same symbol at $e$, for all $i$. If $A\subset B_n(y,r)$ meets $K$, then $A\subset C_n(x)$ for every $x\in A\cap K$. Summing over any admissible cover with $n\ge N_0$, we get $M^{V_c(0)+a}_{N_0,r}(X_1)\ge\nu(K)$. Hence $P^B(0)\ge V_c(0)+a$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{covering}]
It remains to deduce $(\Pb)$ from the lower bound for subshifts. Suppose it fails at level $i$. Write $F_n=F_{i,n}$ and take $J,C$ and the threshold $a$ in the proof of Theorem~\ref{equiv}. Let $\{F'_l\}$ be the corresponding subsequence. Fix $0<\eta<\delta=a/2$. The Bernoulli construction there gives a set $B$ of measure less than $\eta/2$ whose frequency exceeds $a$ infinitely often almost surely. For covering pressure we need this property on the whole symbolic support. For each $l$ choose $M_l\ge l$ such that
\[
 E_l=\{\Av_{F'_h}\ind_B\le\delta\text{ for every }l\le h\le M_l\},
 \qquad \mu(E_l)<\eta 2^{-l-1}/|F'_l|.
\]
Put $B'=B\cup\bigcup_l F'_l E_l$. Then $\mu(B')<\eta$. If $x\in E_l$, all its translates by $F'_l$ belong to $B'$. Otherwise the frequency of $B$ exceeds $\delta$ at some $h$ between $l$ and $M_l$. Thus the frequency of $B'$ exceeds $\delta$ somewhere in each of the prescribed finite intervals at every point.

Give a point in $B'$ the symbol zero and use an independent uniform symbol in $\{0,\ldots,q-1\}$ elsewhere. The resulting invariant measure has entropy at least $(1-\eta)\log q$ by conditioning on the occurrences of $B'$. In each finite interval the condition that zeros have frequency greater than $\delta$ at some index is clopen on the shift. It therefore holds throughout the support. Take this support with identity maps through level $i$ and a point at every later level. At each radius a fixed finite window in addition to $F_n$ requires at most $q^{o(|F_n|)}$ choices by the \fn\ property. The cylinders with at most $(1-\delta)|F_n|$ nonzero entries on $F_n$, $n\in J$, cover this support on every tail. Their total covering weight tends to zero if
\[
            s>b_i(\log 2+(1-\delta)\log q+C)
\]
since $\sum_{n\in J}e^{-C|F_n|}<\infty$ and $|F_n|/t_n\to b_i$. For sufficiently large $q$ this gives $P^B(0)<b_i(1-\eta)\log q\le V_c(0)$, a contradiction. Thus the lower bound forces $(\Pb)$. The reduction to representatives and Propositions~\ref{upper} and~\ref{unbalanced} now give the asserted equivalence.
\end{proof}

\begin{cor}\label{weightedcontinuous}
Let $0<b_1\le\cdots\le b_k<\infty$. On the group of Theorem~\ref{main}(3) each pair $\Delta_{\rm all}=a$, $\Delta_{\rm erg}=b$, $0\le b\le a\le\infty$, is realized by a balanced family with these limiting sizes and $(\Pb)$. If $b_1<b_k$, it is also realized by a family satisfying $(\Pb)$ which is not balanced. In either case, for fixed $a$ and different $b$, one bijection between the two copies of $G$ carries every $F_{i,n}$ to the corresponding $F_{i,n}$. The same binary measure realizes the ergodic differences.
\end{cor}
\begin{proof}
Apply Section~\ref{tri} with parameters $a/b_k,b/b_k$ and put $t_n=r_j/b_k$ throughout stage $j$. We may require the elements of $B_j\cup S_j$ to lie in different right cosets of $H_j$ in $H_{j+1}$ outside $H_j$. In fact $H_j\cap u(V_j)=\{e\}$. When choosing $S_j$ first remove the cosets meeting $B_j$ as well as $H_j$, and retain only one element per remaining coset. This removes at most $r_j(1+|B_j|)$ elements before a further reduction by a factor at most $r_j$. There are sufficiently many left since $a_0\log M_j\sim a_0 j^2r_j$.
For $F_{k,n}$ use the sets in Section~\ref{tri}. For $i<k$ take the union of the first $\lfloor(b_i/b_k)[H_j:H_{j-1}]\rfloor$ right cosets of $H_{j-1}$ in $H_j$ in a common ordering, starting sufficiently late. Place $H_{j-1}$ first, followed by the cosets containing the extra points used at the preceding stage in their order of occurrence. Complete the ordering arbitrarily. The bijections in Section~\ref{tri} can now be chosen coset by coset, carrying designated points to designated points and respecting these orders. At the next stage the whole subgroup lies in the identity coset. Thus the same bijection also works for the simultaneous cyclic permutations of the orders used below.

The lower levels are left \fn\ sequences. To verify $(\Pb)$ uniformly in the choice of cosets, let $U$ be any of the indicated unions and fix $l<j$. Since $H_lU=U$,
\[
 \left|\Av_U f(x)-\int f\,d\mu\right|
 \le \frac{|H_j|}{|U|}\Av_{H_j}
                 \left|\Av_{H_l} f-\int f\,d\mu\right|(x).
\]
The factor $|H_j|/|U|$ is bounded. Let $j$ and then $l$ tend to infinity, using the reverse martingale theorem and bounded convergence. With $H_j$ at the last level there is one tuple per stage, so Proposition~\ref{representative} gives the information formula. Its name is a function of the $H_j$-name of the joint partition. Corollary~\ref{oneextra} applies with this function as $C_j$ and the last observation as $V$. For $B_j$ the same conditional counting argument as in Section~\ref{tri} applies. The normalization multiplies the excess by $b_k$, whence $\Delta_{\rm erg}\le b$. For equality take identical copies of the binary shift with identity maps and the same metric at all levels. By nesting only the last set determines the ball. The same cylinder comparison gives $h^{P}_{\rm top}(Z)=0$ and the tuple count gives $\kappa=a$.

If $b_1<b_k$, let $U_j$ denote the union of cosets at the first level and put $D=\bigcup_j(H_j\setminus(H_{j-1}\cup U_j))$. Then $|D\cap U_j|\le|H_{j-1}|=o(r_j)$, while $|D\cap H_j|/r_j\ge1-b_1/b_k-o(1)$. Evaluating the difference between the last and first probabilities on $D$ rules out balance.
For the balanced family add at stage $j$ all tuples with last set $H_j$ and lower levels given by simultaneous cyclic permutations of the coset order. Averaging uniformly over these permutations gives $m_{H_j}$ at every level. The additional tuples satisfy $(\Pb)$ by the uniform argument, and there are at most $r_j$ per stage. Proposition~\ref{representative} applies to this added sequence, so the information excess and $\kappa$ are unchanged. For equal limiting sizes balance follows directly from nesting.
\end{proof}

Corollary~\ref{finiteindex} and Theorem~\ref{main}(3) leave open the question of which amenable groups satisfy $\Delta_{\rm erg}=\kappa$ for every \fn\ sequence with $(\Pb)$. In particular, can a group admitting an injective homomorphism into a compact metrizable group have a sequence for which $\Delta_{\rm erg}=0<\kappa$? The group in Section~\ref{tri} admits no such homomorphism. Moreover, Corollary~\ref{oneextra} estimates the information at one additional position. It gives no corresponding bound for the joint information at a growing number of positions.

\end{document}